\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,enumitem,needspace,xurl}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks,pdfauthor={Dale James Raymond},pdftitle={The exact de Bruijn--Newman constant of the Davenport--Heilbronn function},pdfsubject={A computer-assisted determination of a positive de Bruijn--Newman constant}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\renewcommand{\DH}{\mathrm{DH}}

\newcommand{\RR}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\erfc}{\operatorname{erfc}}
\newcommand{\suppfile}[1]{\begingroup\urlstyle{tt}\nolinkurl{#1}\endgroup}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\begingroup\urlstyle{rm}\nolinkurl{#1}\endgroup}}
\setlist{nosep,leftmargin=*}
\title{The exact de Bruijn--Newman constant\\of the Davenport--Heilbronn function}
\author{Dale James Raymond\thanks{Copyright \textcopyright\ 2026 Dale James Raymond.
This manuscript is licensed under Creative Commons Attribution 4.0 International:
\url{https://creativecommons.org/licenses/by/4.0/}.}\\[3pt]
\small\href{https://orcid.org/0009-0001-1682-8529}{ORCID: 0009-0001-1682-8529}}
\date{7 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The de Bruijn--Newman constant of the classical Davenport--Heilbronn
function equals the time at which a single quartet of zeros reaches
the real axis. In the wide heat normalisation this time is
$0.230607361896454609860659507485\ldots$.
A rational box isolates the nondegenerate double zero at positive
abscissa and encloses its time to width $10^{-30}$.
At heat $21/100$, all zeros outside the quartet lie in
$|\operatorname{Im}z|<1/5$. A relative strip-contraction theorem
makes them real by heat $23/100$, while the quartet is still nonreal.
The global zero count combines continuous argument-principle computations
on finite contours with a uniform analytic estimate at all greater
heights. The latter uses a phase-centred heated approximate functional
equation, a finite dyadic Dirichlet polynomial and a damped
coefficient-norm inequality.
The proof is unconditional, with explicit error bounds for the numerical
steps and an executable verification package.
\end{abstract}


\section{Introduction}\label{sec:introduction}

The Davenport--Heilbronn function is a classical example of a Dirichlet
series with analytic continuation and a Riemann-type functional equation
whose zeros do not all lie on the critical line
\cite{DavenportHeilbronn1936,BombieriGhosh2011}.
It is formed from the two primitive complex Dirichlet $L$-functions
modulo five by taking a linear combination with conjugate coefficients.
The combination retains the functional equation but loses the Euler
product. This makes it a useful case in which to study the effect of
addition on zero geometry.

For the heat deformation, the question is when all the zeros become
real. If a real even Fourier kernel $\Phi$ has sufficiently rapid decay,
the functions
\[
H_t(z)=\int_0^\infty e^{tu^2}\Phi(u)\cos(zu)\dd u
\]
satisfy the backward heat equation $\partial_tH_t=-\partial_z^2H_t$.
De Bruijn's strip-contraction theorem and the theory of real-zero-preserving
transforms provide the classical framework
\cite{deBruijn1950,Newman1976,NewmanWu2020}.
For arithmetic families, the existence and sign of generalised Newman
constants have been studied by Stopple and Dobner
\cite{Stopple2014,Dobner2021}.
The aim here is to determine the exact threshold for the
Davenport--Heilbronn completion and heat normalisation defined below.

The numerical value of the relevant collision, near $0.230607$, is
already visible in earlier Davenport--Heilbronn investigations;
quantitative lower and upper bounds are discussed in
Section~\ref{sec:related}. The task is to prove that the quartet involved
in this collision is the last to reach the real axis. That requires
control of every other zero, including zeros at arbitrarily large height.

The argument uses the marked-quartet contraction method developed for
the principal Epstein zeta function of discriminant $-15$
\cite{RaymondQ15}. The version needed here is proved in
Section~\ref{dhcontract:mainsection}, with all its analytic hypotheses
stated. The arithmetic estimates are derived for the degree-one
Davenport--Heilbronn function. At time $t_0=21/100$, every unmarked
zero is shown to lie in $|\im z|<1/5$.
Relative contraction then makes these zeros real by
$t_0+(1/5)^2/2=23/100$. The marked quartet lands strictly later,
at the certified time $t_*$.

The initial zero count is obtained from a shifted theta integral at low
and intermediate heights and a phase-centred heated approximate
functional equation over the longer finite range. At greater heights,
a dyadic Dirichlet polynomial and a damped convolution inequality give
a uniform analytic bound. Explicit curve-to-polygon estimates justify
the argument-principle computations throughout the finite range.
The use of a finite computation together with an analytic tail is
related to the quantitative heat-flow methods developed for the Riemann
$\xi$ function in \cite{Polymath2019}.

\paragraph{Organisation.}
Section~\ref{sec:definition} fixes the function, normalisation and exact
statement. Sections~\ref{sec:local} and \ref{sec:initialstrip} establish
the local collision, moving disks and outer strip.
Sections~\ref{dhafe:mainsection}--\ref{sec:finite} prove the global census.
The relative contraction theorem then yields the main result in
Section~\ref{sec:completion}. Section~\ref{sec:reproducibility} and
Appendix~\ref{app:arithmetic} describe the executable certificates and
their numerical assumptions.

\subsection{Relation to earlier Davenport--Heilbronn computations}
\label{sec:related}

The classical zero geometry and the rightmost zero abscissa are analysed
in detail by Bombieri and Ghosh \cite{BombieriGhosh2011}.
Numerical investigations of the unheated counterexample include
Spira \cite{Spira1994} and Balanzario and S\'anchez-Ortiz
\cite{BalanzarioSanchezOrtiz2007}.
Proposition~\ref{prop:initialstrip} uses the sufficient direction of the
Euler-product phase criterion to obtain an initial strip.
A related sharpness result concerns the prime zeta function
$P(s)=\sum_p p^{-s}$. Let $\sigma_P$ solve
$2^{-\sigma_P}=\sum_{p\ge3}p^{-\sigma_P}$.
C\'aceres \cite[Theorem~2.1]{Caceres2026PrimeZeta} uses simultaneous
approximation of the prime phases to show that the real parts of the
zeros of $P$ in $\re s>1$ have closure $[1,\sigma_P]$, with no zero
on $\re s=\sigma_P$.

Several recent preprints and research records report quantitative heat
bounds. In the wide clock of \eqref{eq:heat}, C\'aceres reports
$0.228<\Lambda_f\le3.125$ \cite[Theorem~10.2]{Caceres2026DHBounds}.
The teal-sea research record reports
$0.2304<\Lambda_{\DH}\le0.7696992583210755065522$ and explicitly
discusses conversion between the two heat conventions
\cite{TealSea2026DHBounds}.
McGreevy states $0.230607\le\Lambda_{\DH}\le1.6025$
\cite[Chapter~56, Theorem~7.6]{McGreevy2026DHBounds}.
C\'aceres and McGreevy use $s=1/2+\ii z/2$ and the same backward
heat clock; their positive constant factors in the completion do not
change its zeros or threshold.

A separate research manuscript by Nozero Day reports a certified lower
bound $\Lambda_{\DH}>0.23$ and an upper bound $\Lambda_{\DH}\le0.58$
in the same heat normalisation \cite{NozeroDay2026DHBounds}.
The upper bound is explicitly conditional on four unfinished analytic
estimates, labelled O1--O4 in that source.
These preprint and research results are cited for comparison; their
computational certificates are not inputs to the present proof.

The result proved here is the equality between the global threshold
and the isolated double-zero time. The proof covers every height.
\section{The function, normalisation and main result}\label{sec:definition}

Let $\chi$ be the primitive odd Dirichlet character modulo five satisfying
$\chi(2)=\ii$. Define
\begin{equation}\label{eq:kappa}
\kappa=\frac{\sqrt{10-2\sqrt5}-2}{\sqrt5-1},\qquad
D(s)=\frac{1-\ii\kappa}{2}L(s,\chi)
       +\frac{1+\ii\kappa}{2}L(s,\bar\chi).
\end{equation}
For $\re s>1$ its Dirichlet coefficients are real and periodic:
\begin{equation}\label{eq:coefficients}
D(s)=\sum_{n\ge1}a_n n^{-s},\qquad
(a_0,a_1,a_2,a_3,a_4)=(0,1,\kappa,-\kappa,-1).
\end{equation}
In particular $0<\kappa<1$ and $|a_n|\le1$.
Put
\begin{equation}\label{eq:completion}
\gamma(s)=\left(\frac5\pi\right)^{(s+1)/2}
                 \Gamma\left(\frac{s+1}{2}\right),\qquad
C(s)=\gamma(s)D(s).
\end{equation}
The Gauss sum and root number of $\chi$ are
\[
\tau(\chi)=-2\sin(\pi/5)+2\ii\sin(2\pi/5),\qquad
\frac{\tau(\chi)}{\ii\sqrt5}
  =\frac{1+\ii\kappa}{1-\ii\kappa}.
\]
The primitive Dirichlet functional equations therefore give
\begin{equation}\label{eq:functional}
C(s)=C(1-s),\qquad C(\bar s)=\overline{C(s)}.
\end{equation}
The completion is entire. No polynomial factor such as $s(s-1)$ is
inserted into \eqref{eq:completion}.

For $\re v>0$, let
\begin{equation}\label{eq:theta}
\Theta(v)=\sum_{n\ge1}na_n e^{-(\pi/5)n^2v},\qquad
\Theta(v)=v^{-3/2}\Theta(1/v).
\end{equation}
The second identity follows by Poisson summation with the period-five
coefficients, equivalently from the two odd-character theta identities
and the displayed root number. The Mellin identity is
\[
C(s)=\int_0^\infty\Theta(v)v^{(s+1)/2}\frac{\dd v}{v}.
\]
Substituting $v=e^{4u}$ and using \eqref{eq:theta} yields
\begin{equation}\label{eq:kernel}
\Phi(u)=8e^{3u}\Theta(e^{4u}),\qquad
C((1+\ii z)/2)=\int_0^\infty\Phi(u)\cos(zu)\dd u.
\end{equation}
The kernel is even, real on the real axis and holomorphic in
$|\im u|<\pi/8$. Its double-exponential decay justifies the heat family
\begin{equation}\label{eq:heat}
H_t(z)=\int_0^\infty e^{tu^2}\Phi(u)\cos(zu)\dd u,
\qquad C_t=e^{(t/4)\partial_s^2}C,
\qquad H_t(z)=C_t((1+\ii z)/2).
\end{equation}
All space and time derivatives exist locally uniformly, and
$\partial_tH_t=-\partial_z^2H_t$.
The analytic details, including the genuine Gaussian representation
of the heat semigroup, appear in Section~\ref{dhcontract:mainsection}.

\begin{definition}
Let $\mathcal A=\{t\in\RR:H_t\text{ has only real zeros}\}$ and
$\Lambda_{\DH}=\inf\mathcal A$. Theorem~\ref{thm:main} proves directly
that $\mathcal A$ is a nonempty proper closed half-line.
\end{definition}

\Needspace{23\baselineskip}
\begin{theorem}\label{thm:main}
There is a unique solution $(x_*,t_*)$ of
$H_t(x)=\partial_xH_t(x)=0$ in the rational rectangle
$x_-<x<x_+$, $t_-<t<t_+$, where
\begin{align*}
x_-&=480.690231042507227483761322314997,\\
x_+&=480.690231042507227483761322314998,\\
t_-&=0.230607361896454609860659507485,\\
t_+&=0.230607361896454609860659507486.
\end{align*}
This solution is a nondegenerate real double zero. Every zero of $H_t$
is real if and only if $t\ge t_*$. Consequently
\begin{equation}\label{eq:exactconstant}
\boxed{\begin{aligned}
\Lambda_{\DH}&=t_*,\\
0.230607361896454609860659507485&<\Lambda_{\DH},\\
\Lambda_{\DH}&<0.230607361896454609860659507486.
\end{aligned}}
\end{equation}
\end{theorem}

The decimals in this statement are exact rational endpoints. The theorem
does not assert that the constant has a finite decimal expansion.
The conclusion is unconditional; no critical-line hypothesis for either
constituent Dirichlet $L$-function is used.

\begin{remark}[Time conventions]\label{rem:conventions}
In the variable $w$ with $s=1/2+\ii w$, the heat equation
$\partial_\tau h_\tau=-\partial_w^2h_\tau$ corresponds to
$h_\tau(w)=H_{4\tau}(2w)$. Its threshold is therefore
$\Lambda_{\DH}/4$. All numbers in this paper use \eqref{eq:heat}.
For the approximate functional equation it is convenient to write
$s=(1+y)/2+\ii T$; the corresponding wide point is $z=2T-\ii y$.
Reality and evenness supply the reflected regions.
\end{remark}

\begin{remark}[Arithmetic symmetrisation]\label{rem:symmetrisation}
Let $\phi=\arctan\kappa$ and
$F(z)=e^{-\ii\phi}\gamma((1+\ii z)/2)L((1+\ii z)/2,\chi)$.
The functional equation makes $F$ a real entire function and gives
\[
H_0(z)=\frac{F(z)+F(-z)}{2\cos\phi}.
\]
Thus the positive threshold in \eqref{eq:exactconstant} belongs to the
specified arithmetic symmetrisation. Any critical-line theorem for
the individual constituents concerns a different entire function and
does not supply the global zero exclusion proved here.
\end{remark}
\section{The isolated collision and the low zero census}\label{sec:local}

All constants in this section are evaluated with directed Arb arithmetic
at 650 bits. The numerical assertions are finite inequalities in the
theta-integral evaluator described below, with analytic errors added
before any sign or inclusion comparison. The original inputs and outputs
are retained as Supplement~S1; Section~\ref{sec:reproducibility} specifies
their identities and executable producers.

\subsection{The local double zero}

Take the exact decimal rational centre
\begin{align*}
x_c&=480.6902310425072274837613223149970635794058411817526021,\\
t_c&=0.2306073618964546098606595074855350275979184367701596338.
\end{align*}
Let $\mathcal B$ be the closed real box
$|x-x_c|\le10^{-30}$, $|t-t_c|\le10^{-30}$.

\begin{lemma}[Certified local fold]\label{local:fold}
There is a unique solution of $H_t(x)=\partial_xH_t(x)=0$ in
$\mathcal B$. It satisfies
\[
|x_*-x_c|<1.60\times10^{-44},\qquad
|t_*-t_c|<8.80\times10^{-45},\qquad
\partial_x^2H_{t_*}(x_*)>4.5\times10^{-81}.
\]
In particular it lies in the rational rectangle of
Theorem~\ref{thm:main}.
\end{lemma}

\begin{proof}
The actual derivatives of the theta integral are enclosed by the
trapezoidal sum with step $h=1/512$, endpoint $U=2$ and theta terms
$n\le32$. For $0\le k\le6$, the absolute error assigned to each
derivative is $10^{-140}$. The following estimates justify this allowance.

On the lines $|\im u|=1/8$, put
$a=(\pi/5)\cos(1/2)>0.55$. For $u\ge0$,
\[
\sum_{n\ge1}n e^{-a n^2e^{4u}}
\le e^{-a e^{4u}}\left(1+\frac1{2ae^{4u}}\right)
\le2e^{-a e^{4u}}.
\]
The sum of the full-line boundary norms, with the half-line factor,
is below $2\times10^{30}$, uniformly for $480\le x\le482$,
$0\le t\le1$ and $k\le6$. Indeed the integrand is bounded by
\[
16e^{482/8}\max\{1,(u+1/8)^6\}
   e^{u^2+3u-ae^{4u}}.
\]
Its integral on $[0,1]$ is bounded directly, while
$ae^{4u}\ge u^2+9u$ for $u\ge1$ bounds the remainder by an
elementary exponential moment. The infinite trapezoidal-rule error is
therefore at most
\[
\frac{2\times10^{30}}{e^{128\pi}-1}<4.58\times10^{-145}.
\]
The omitted theta terms are bounded by
$34e^{-(3/5)33^2}$ before multiplication by the elementary node factors;
their total is below $1.75\times10^{-273}$.
For $u\ge2$ the envelope
$16u^6e^{u^2+3u-(3/5)e^{4u}}$ has logarithmic derivative below $-1000$.
The omitted real nodes consequently contribute less than $10^{-750}$.

To control variation across $\mathcal B$ without losing the oscillatory
cancellation, shift the full Fourier contour to $\im u=3/8$.
Since $(\pi/5)\cos(3/2)>1/25$ and
\[
\sum_{n\ge1}n e^{-\beta n^2}
\le\frac{e^{-\beta}}{(1-e^{-\beta})^2}
\le700e^{-\beta}\qquad(\beta\ge1/25),
\]
the same derivatives are bounded by
\[
5600e^{-180}\left(400e^{10}+1\right)<10^{-65}.
\]
For the integral tail this uses
$e^{4u}/25\ge u^2+8u$ on $u\ge2$; on $[0,2]$ the remaining
factors are bounded directly. The vertical closing integrals vanish by
the same double-exponential bound.

For $F(x,t)=(H_t(x),\partial_xH_t(x))$, the heat equation gives
\[
DF=\begin{pmatrix}H_x&-H_{xx}\\H_{xx}&-H_{xxx}\end{pmatrix}.
\]
Centre evaluations and the variation bound
$2\times10^{-30}\times10^{-65}$ enclose this matrix on the whole box.
The fixed rational preconditioner $Y$ in Supplement~S1 satisfies
\[
\sup_{\mathcal B}\|I-YDF\|_\infty<1.60\times10^{-14}.
\]
The interval image of $(x,t)\mapsto(x,t)-YF(x,t)$ lies strictly inside
$\mathcal B$, with displacements bounded by the two numbers in the
statement. Banach's theorem gives the unique fixed point. The matrix
$Y$ is nonsingular, because $YDF$ is within distance less than one of
the identity. Hence the fixed point is a zero of $F$.
The whole-box enclosure of $H_{xx}$ has centre
$4.5458403813947\times10^{-81}$ and radius below
$2.48\times10^{-95}$, proving nondegeneracy.
\end{proof}

At this fold the local expansion is
\begin{equation}\label{eq:foldexpansion}
H_{t_*+h}(x_*+w)
=\frac{H_{xx}(x_*,t_*)}{2}(w^2-2h)
  +O(|w|^3+|h||w|+h^2).
\end{equation}
The Weierstrass quadratic has discriminant $8h+O(h^2)$.
Thus nonreal conjugate zeros occur for every sufficiently small negative
$h$. Real-zero preservation then gives $\Lambda_{\DH}\ge t_*$.

\subsection{Uniform counting disks}

\begin{lemma}[Uniform isolation]\label{local:disks}
For every real $t\in[21/100,0.230608]$, each of the disks
\[
|z-x_c|<7/20,\qquad |z-x_c|<1/2
\]
contains exactly two zeros of $H_t$, counted with multiplicity, and
neither boundary contains a zero. The reflected disks about $-x_c$
have the same property.
\end{lemma}

\begin{proof}
Write $w=z-x_c$, $h=t-t_c$ and $D_0=0.020608$.
Expand in both variables using the heat equation:
\[
H_{t_c+h}(x_c+w)
=\sum_{k,m\ge0}\frac{(-1)^mH_{t_c}^{(k+2m)}(x_c)}{k!m!}w^kh^m.
\]
The retained polynomial has $0\le k\le32$, $0\le m\le16$;
its derivative inputs have order at most 64. The trapezoidal boundary
norm is bounded by
\[
32e^{482/8}\left(2(17/8)^{64}e^{10}+e^{-2}\right).
\]
On $[0,2]$ this follows by direct majorisation; on $u\ge2$ the inequality
$ae^{4u}\ge u^2+4u+64\log(u+1/8)$ leaves an $e^{-u}$ tail.
The resulting derivative error is below $4.23\times10^{-122}$;
the assigned error $10^{-115}$ includes both other truncations.

On the complex bidisk $|w|\le4$, $|h|\le1$, shifting to
$\im u=3/8$ gives
\[
|H_{t_c+h}(x_c+w)|
\le5600e^{-476(3/8)+1/5}\left(2e^{41/2}+1/5\right)
<10^{-63}=:M_0.
\]
The two-variable Cauchy estimate therefore bounds the discarded series
on $|w|\le r$, $|h|\le D_0$ by
\begin{equation}\label{eq:diskremainder}
M_0\frac{(r/4)^{33}+D_0^{17}}{(1-r/4)(1-D_0)}.
\end{equation}
It is below $2.8\times10^{-92}$ for both radii.
Let $a=H_{xx}(x_c,t_c)/2>0$. Directed summation of every retained term
other than $aw^2$, followed by \eqref{eq:diskremainder}, gives
\[
\sup_{|w|=7/20,\ |h|\le D_0}
 \frac{|H_{t_c+h}(x_c+w)-aw^2|}{|aw^2|}<0.600,
\]
and the corresponding ratio at $r=1/2$ is below $0.462$.
Rouch\'e's theorem proves the counts uniformly in time.
Reality and evenness give the reflected assertions.
\end{proof}

\subsection{The low rectangle and the marked endpoint}

At $t_0=21/100$, let
\[
\mathcal R_0=\{z:0\le\re z\le600,\quad1/5\le\im z\le11/10\}.
\]
The nonvanishing normaliser $e^{3z/8}$ is useful for the entire function
$g(z)=e^{3z/8}H_{t_0}(z)$.

\begin{lemma}[Low census and identification]\label{local:endpoint}
The boundary of $\mathcal R_0$ is zero-free and its interior contains
exactly one zero. That zero lies within $10^{-6}$ of the exact rational
point
\begin{align*}
\re z_0&=480.7013029470282215468249707163414588188372459177903383,\\
\im z_0&=0.20451640658501081972528438277956546104293961225231267.
\end{align*}
This disk is above $\im z=1/5$ and inside the positive inner disk of
Lemma~\ref{local:disks}.
\end{lemma}

\begin{proof}
On the complete boundary, derivatives of $H_{t_0}$ through order 32
are evaluated by the same theta rule. The assigned error per real and
imaginary component is $10^{-125}$: the trapezoidal error is below
$1.38\times10^{-126}$, from the boundary majorant
\[
32e^{75}\left(2(17/8)^{32}e^{226/25}+1\right),
\]
and the theta and real-node tails are smaller.
At a segment midpoint $c$, the Taylor coefficients of $g$ are obtained
from
\[
\frac{g^{(k)}(c)}{k!}
=\frac{e^{3c/8}}{k!}\sum_{j=0}^k
       \binom kj(3/8)^{k-j}H_{t_0}^{(j)}(c).
\]
On the radius-four Cauchy disk about each midpoint, the shift
$\im u=3/8$ cancels the normalising exponential and gives
\[
|g(z)|\le5600\left(2e^{426/25}+1/5\right)<10^{12}.
\]
Consequently a segment of half-length $r$ has Taylor remainder at most
\[
E=10^{12}\frac{(r/4)^{33}}{1-r/4}.
\]
The segment is accepted only when
\begin{equation}\label{eq:lowaccept}
\sum_{k=1}^{32}\left|g^{(k)}(c)/k!\right|r^k+E
 <\frac45|g(c)|;
\end{equation}
otherwise it is bisected. The 2,026 accepted rational segments cover
the full boundary and have minimum strict margin greater than
$1.8552\times10^{-6}$. Condition~\eqref{eq:lowaccept} places the
entire image of each segment in a disk excluding zero. Principal
arguments relative to the midpoint therefore determine its continuous
argument increment. The directed sum divided by $2\pi$ lies in
$[1-2.96\times10^{-14},1+2.96\times10^{-14}]$.
The argument principle gives the count one.

For the endpoint identification, expand $H_{t_0}$ about $z_0$ to degree
eight. On its radius-four disk, the preceding bound gives
$|H_{t_0}|<10^{-63}$, so the remainder on radius $r=10^{-6}$ is at most
$10^{-63}(r/4)^9/(1-r/4)$. Including the actual constant residual and
all higher terms, the Rouch\'e ratio against
$H'_{t_0}(z_0)(z-z_0)$ is below $2.532\times10^{-6}$.
There is exactly one zero in that disk. Its exact containment inequalities
identify it with the one counted in $\mathcal R_0$.
\end{proof}

As a supplementary consistency check, at $t=0.230608$ the real values
at $x_c-1/500$, $x_c$, $x_c+1/500$ have signs $+,-,+$.
Their absolute values exceed $2.9\times10^{-87}$, while their enclosing
radii are below $2\times10^{-140}$. The two real zeros exhaust the
positive inner disk at that time. The argument identifying the unique
landing time, rather than only these endpoint signs, is given in
Section~\ref{dhcontract:mainsection}.
\section{A uniform outer strip}\label{sec:initialstrip}

The initial strip can be obtained directly from the Euler products of
the two constituents. This is the sufficient phase-bound mechanism in
the Davenport--Heilbronn zero geometry \cite{BombieriGhosh2011}.

\begin{proposition}\label{prop:initialstrip}
Set the exact rational
\[
\sigma_h=1.1203624981833250618014589222646378428151.
\]
Every zero of $C(s)$ lies in
$1-\sigma_h<\re s<\sigma_h$. At $t_0=21/100$, every zero of $H_{t_0}$
satisfies $|\im z|<1.058016313<11/10$.
\end{proposition}

\begin{proof}
On $\re s>1$, both constituent $L$-functions are nonzero and
\[
\log\frac{L(s,\chi)}{L(s,\bar\chi)}
=\sum_{p\equiv2,3\ (5)}\pm\log\frac{1+\ii p^{-s}}{1-\ii p^{-s}},
\]
where the branch tends to zero as $\re s\to\infty$.
For $|w|\le r<1$,
$|\im\log((1+w)/(1-w))|\le2\arctan r$.
With
\[
B(\sigma)=\sum_{p\equiv2,3\ (5)}\arctan(p^{-\sigma}),
\]
the quotient's continuous argument has absolute value at most
$2B(\sigma)$. A zero of $D$ would require that quotient to equal
$-(1+\ii\kappa)/(1-\ii\kappa)$, whose smallest absolute argument is
$\pi-2\arctan\kappa$. Thus
\begin{equation}\label{eq:primecriterion}
B(\sigma)<\pi/2-\arctan\kappa
\end{equation}
excludes zeros at that real part and all larger ones.

For completeness, the prime sum is evaluated with an explicit convergent
acceleration. Let $\chi_0$ be the principal character modulo five,
$\chi_2$ its quadratic character, and $\chi_4$ the odd character modulo
four. Put
\[
F(r)=\log\frac{L(r,\chi_0)}{L(r,\chi_2)},\qquad
c(n)=(\mu*\chi_4)(n)\quad(n\text{ odd}).
\]
Absolute convergence of the Euler products gives
\begin{equation}\label{eq:primeacceleration}
B(\sigma)=\frac12\sum_{\substack{n\ge1\\n\text{ odd}}}
                    \frac{c(n)}nF(n\sigma).
\end{equation}
Indeed $F(r)=2\sum_{p\equiv2,3\ (5)}
\sum_{\substack{k\ge1\\k\text{ odd}}}p^{-kr}/k$.
For odd $m$ the coefficient of $p^{-m\sigma}$ on the right of
\eqref{eq:primeacceleration} is $m^{-1}\sum_{n\mid m}c(n)=\chi_4(m)/m$.
Even powers are absent, as in the arctangent series.
At odd prime powers, $c(p^a)=0$ for $p\equiv1\pmod4$ and
$c(p^a)=2(-1)^a$ for $p\equiv3\pmod4$. In particular $|c(n)|\le n$.

For $r>1$, direct Euler-product and integral estimates give
\[
0<F(r)\le
 \frac{2(1+2/(r-1))}{1-2^{-2r}}2^{-r}.
\]
For $\sigma\ge28/25$, the omitted odd terms $n>192$ in
\eqref{eq:primeacceleration} have total absolute value at most
\[
\frac32\frac{2^{-193\sigma}}{1-2^{-2\sigma}}
 <3\,2^{-193\sigma}.
\]
The finite sum is computed at 768 bits using
\begin{align*}
L(r,\chi_0)&=(1-5^{-r})\zeta(r),\\
L(r,\chi_2)&=5^{-r}\bigl(\zeta(r,1/5)-\zeta(r,2/5)
                          -\zeta(r,3/5)+\zeta(r,4/5)\bigr).
\end{align*}
All logarithm arguments are enclosed in positive intervals. Adding the
tail enclosure, the strict directed comparison at $\sigma_h$ is
\[
B(\sigma_h)-(\pi/2-\arctan\kappa)<-2.7519\times10^{-40},
\]
with combined arithmetic and series error below $7\times10^{-65}$.
This proves \eqref{eq:primecriterion}. Functional equation and reality
give the reflected half-plane exclusion for $C$.

In the wide variable the initial half-width is $2\sigma_h-1$.
De Bruijn's strip contraction gives the squared half-width
$(2\sigma_h-1)^2-2t_0$, whose square root is less than $1.058016313$.
All inequalities are strict. The scalar producer and complete endpoints
are part of Supplement~S1.
\end{proof}
\section{An approximation formula for the actual heat deformation}
\label{dhafe:mainsection}

The estimates in this section concern the actual completed function, including
its gamma factor.  Set
\[
 D(s)=\sum_{n\geq1}a_n n^{-s},\qquad
 \gamma(s)=\left(\frac5\pi\right)^{(s+1)/2}
             \Gamma\!\left(\frac{s+1}{2}\right),\qquad C(s)=\gamma(s)D(s),
\]
with the real, period-five coefficients
\[
 (a_0,a_1,a_2,a_3,a_4)=(0,1,\kappa,-\kappa,-1),\qquad
 \kappa=\frac{\sqrt{10-2\sqrt5}-2}{\sqrt5-1}.
\]
Thus \(C(s)=C(1-s)\) and
\(\overline{C(\overline s)}=C(s)\).  The real Gaussian representation of
the heat deformation is
\begin{equation}
 C_t(s)=\frac1{\sqrt{\pi t}}\int_{\mathbb R}e^{-v^2/t}C(s+v)\,dv
       =e^{(t/4)\partial_s^2}C(s),\qquad t>0.
 \label{dhafe:heat}
\end{equation}
All estimates below use the exact constants
\begin{equation}
 t=\frac{21}{100},\quad a=\frac t4,\quad
 B=\frac15,\quad Y=\frac{11}{10},\quad
 \lambda=\frac1{10},\quad \beta=\frac\pi4,\quad
 d_*=\frac15,\quad \sigma_1=\frac65.
 \label{dhafe:constants}
\end{equation}
For \(s=(1+y)/2+\ii T\), where \(B\leq y\leq Y\), put
\[
\begin{gathered}
 N=\sqrt{\frac{5T}{2\pi}},\qquad L=\log N,\qquad
 \alpha(s)=\frac{\gamma'(s)}{\gamma(s)},\\
 M_t(s)=\gamma(s)e^{a\alpha(s)^2},\qquad
 R_t(s)=\frac{M_t(1-s)}{M_t(s)}.
\end{gathered}
\]
The gamma arguments appearing here have positive real parts.  In particular,
\(M_t\) is holomorphic and nonzero in the region under consideration.
Write
\[
 F_\lambda(z)=\frac12\operatorname{erfc}
                    \left(-\frac{z}{2\sqrt\lambda}\right),\qquad
 \omega=T+\frac{t\pi}{8}.
\]

\begin{theorem}[Uniform approximation]\label{dhafe:theorem}
For every \(N\geq250\) and \(B\leq y\leq Y\), define
\begin{align}
 A(s)&=\sum_{n\geq1}a_n
 n^{-(1+y)/2-(t/2)L}e^{t\log^2 n/4}
 F_\lambda(L-\log n)e^{-\ii\omega\log n},\label{dhafe:nominal-plus}\\
 S_-(s)&=\sum_{n\geq1}a_n
 n^{-(1-y)/2-(t/2)L}e^{t\log^2 n/4}
 F_\lambda(L-\log n)e^{\ii\omega\log n}.\label{dhafe:nominal-minus}
\end{align}
These series converge absolutely.  They satisfy
\begin{equation}
 \frac{C_t(s)}{M_t(s)}=A(s)+R_t(s)S_-(s)+\mathcal E(s),\qquad
 |R_t(s)|\leq1.001N^{-y},
 \label{dhafe:afe}
\end{equation}
with
\begin{equation}
 |\mathcal E(s)|<0.032\quad(N\geq250),\qquad
 |\mathcal E(s)|<0.00202\quad(N\geq1000).
 \label{dhafe:uniform-errors}
\end{equation}
The inequalities hold throughout the indicated continuous regions.
\end{theorem}

\subsection{Coefficient bounds and gamma estimates}
\label{dhafe:gamma-subsection}

Let \(\mu=2(1+\kappa)/5\).  Since \(1/4<\kappa<3/10\), comparison of
the five partial sums in one period gives
\[
 \sum_{n\leq x}|a_n|\leq\mu(x+1)\qquad(x\geq1).
\]
Partial summation therefore yields the useful absolute convergence bound
\begin{equation}
 \sum_{n\geq1}|a_n|n^{-6/5}
 =\frac65\int_1^\infty
       \left(\sum_{n\leq x}|a_n|\right)x^{-11/5}\,dx
 \leq7\mu<4.
 \label{dhafe:absolute-series}
\end{equation}

For \(\operatorname{Re}z>0\), Euler summation for the digamma function,
followed by integration of the absolute remainder, gives
\[
 \left|\psi(z)-\log z+\frac1{2z}\right|
 \leq\frac12\int_0^\infty\frac{du}{|u+z|^2}
 \leq\frac{\pi}{4|\operatorname{Im}z|}.
\]
The real parts of \(s\) and \(1-s\) lie in \([-1/20,21/20]\).  Applying
this inequality to \(z=(s+1)/2\) gives
\begin{equation}
 |\alpha(s)-(L+\ii\beta)|\leq\frac3T,\qquad
 |\alpha(1-s)-(L-\ii\beta)|\leq\frac3T.
 \label{dhafe:alpha}
\end{equation}
Indeed, the bounds for the logarithm, the term \(1/(2z)\), and the
remainder contribute at most
\((1.025+0.5+\pi/4)/T<3/T\).

The absolutely convergent trigamma series gives
\[
 |\psi'(z)|\leq
 \sum_{n\geq0}\frac1{|z+n|^2}
 \leq\frac1{|\operatorname{Im}z|^2}
       +\frac\pi{2|\operatorname{Im}z|}.
\]
Consequently, on a horizontal segment at height \(T\),
\begin{equation}
 |\alpha'|<\frac1T,\qquad |\alpha|\leq L+1.
 \label{dhafe:horizontal-gamma}
\end{equation}
On a segment joining \(s\) to \(s+u+\ii\xi\), with \(u>0\) and
\(|\xi|\leq T/2\), the corresponding bound is
\(|\alpha'|\leq4/T^2+\pi/(2T)<2/T\).  Taylor's formula for a
holomorphic logarithm of \(\gamma\) thus proves
\begin{equation}
 \left|\frac{\gamma(s+u+\ii\xi)}
 {\gamma(s)e^{\alpha(s)(u+\ii\xi)}}-1\right|
 \leq\frac{u^2+\xi^2}{T}
          \exp\left(\frac{u^2+\xi^2}{T}\right).
 \label{dhafe:gamma-linearization}
\end{equation}
These estimates apply also at negative height by conjugation.

Integrating \(\operatorname{Re}\alpha\) along the segment between the
two real parts, and using \eqref{dhafe:horizontal-gamma} for the heat
factor, gives
\begin{equation}
 |R_t(s)|\leq
 N^{-y}\exp\left(\frac{y\{3+(t/2)(L+1)\}}{T}\right)
 \leq1.001N^{-y}.
 \label{dhafe:ratio}
\end{equation}
The final scalar inequality holds at \(N=250\) and remains valid thereafter:
both \(1/T\) and \(L/T\) decrease in this range.

\subsection{An exact complementary-contour identity}
\label{dhafe:identity-subsection}

For \(d>\max(0,1-\operatorname{Re}s)\), set
\begin{equation}
 I_\pm(s)=\frac1{2\pi\ii}
 \int_{\operatorname{Re}w=d}
 C(s+w)e^{\lambda w^2\mp\ii\beta w}\,\frac{dw}{w}.
 \label{dhafe:complementary-kernels}
\end{equation}

\begin{lemma}\label{dhafe:identity}
The exact identity
\begin{equation}
 C(s)=I_+(s)+I_-(1-s)
 \label{dhafe:complementary}
\end{equation}
holds wherever the integrals in
\eqref{dhafe:complementary-kernels} are initially defined, and hence by
analytic continuation wherever their contour continuations are used.
\end{lemma}
\begin{proof}
Move the contour for \(I_+\) to a negative vertical line.  Since \(C\)
is entire, only the pole at \(w=0\), with residue \(C(s)\), is crossed.
The Gaussian factor makes the horizontal sides tend to zero.  On the
negative line, replace \(w\) by \(-w\) and use \(C(s-w)=C(1-s+w)\).
The kernel changes to \(e^{\lambda w^2+\ii\beta w}\), giving the
second term in \eqref{dhafe:complementary} with the required sign.
Finite vertical-strip growth of the completed Dirichlet functions,
together with \(e^{-\lambda(\operatorname{Im}w)^2}\), justifies the
contour limits.
\end{proof}

Apply \eqref{dhafe:heat} to \eqref{dhafe:complementary}.  In the
reflected heat integral replace \(v\) by \(-v\).  For either argument,
write \(\sigma\) for its real part and choose the vertical line separately
at each real \(v\):
\begin{equation}
 d(v)=\max(d_*,d_0-v),\qquad
 d_0=\sigma_1-\sigma,\qquad u(v)=v+d(v).
 \label{dhafe:adaptive}
\end{equation}
Thus \(u(v)\geq d_0>0\) and
\(\operatorname{Re}(s+u(v))\geq6/5\), so
\eqref{dhafe:absolute-series} applies everywhere.
In the present strip \(d_0\leq5/4<13/10\).

Replace the gamma factor in this double integral by
\(\gamma(s)e^{\alpha(s)(v+w)}\).  The Gaussian integral in \(v\)
and the inverse-Laplace identity
\[
 \frac1{2\pi\ii}\int_{\operatorname{Re}w=d}
     e^{\lambda w^2+zw}\,\frac{dw}{w}=F_\lambda(z)
 \qquad(d>0)
\]
show that the resulting first model is \(M_t(s)\widetilde A(s)\), where
\begin{equation}
 \widetilde A(s)=
 \sum_{n\geq1}a_n n^{-s-(t/2)\alpha(s)}
 e^{t\log^2n/4}F_\lambda\bigl(\alpha(s)-\ii\beta-\log n\bigr).
 \label{dhafe:exact-alpha-model}
\end{equation}
The reflected model has \(+\ii\beta\) in the argument of \(F_\lambda\).
For an individual \(n\), the positive \(w\)-line can be moved freely;
the bounds below supply an integrable absolute majorant for the sum
and the adaptive double integral.  Fubini's theorem therefore gives the
actual-function identity
\begin{equation}
 C_t(s)=M_t(s)\widetilde A(s)
       +M_t(1-s)\widetilde S_-(s)+E_+(s)+E_-(1-s).
 \label{dhafe:exact-error-identity}
\end{equation}
The errors are precisely the discarded gamma-linearisation terms.

\subsection{The near-contour error}
\label{dhafe:near-subsection}

Put
\[
 \eta=\frac1T,\quad e=\frac3T,\quad b_0=\lambda-\eta,\quad
 D_0=1-t\eta,\quad
 K_0=\sqrt{\frac\pi{b_0}}e^{e^2/(4b_0)},\quad
 V_0=\frac1{2b_0}+\frac{e^2}{4b_0^2}.
\]
Here \(e\) denotes a positive error parameter, not the base of the
exponential function.  Set \(\ell_\pm=L\pm e\),
\(B_0=\beta+e\), and
\[
 m=\frac{t(\ell_++2\eta d_*)}{2D_0}.
\]
The signed real quantity
\(c=\operatorname{Im}\alpha(s)-\beta\), or
\(c=\operatorname{Im}\alpha(1-s)+\beta\) in the reflected term,
has \(|c|\leq e\).  Its Gaussian integral is kept in the form
\(\int e^{-b_0\xi^2-c\xi}\,d\xi\).  Completing the square gives
its constant and quadratic moments as at most \(K_0\) and \(K_0V_0\).
In particular there is no extraneous factor of two from replacing
the signed linear term by \(e|\xi|\).

Using \(|w|\geq d_*\), \eqref{dhafe:absolute-series}, and
\eqref{dhafe:gamma-linearization}, the resulting bound is
\begin{equation}
 \frac{|E_{\mathrm{near}}(s)|}{|M_t(s)|}
 \leq\frac{4\eta K_0}{2\pi d_*}
       e^{-a(\ell_-^2-B_0^2)}
       \{J_++J_-(d_0)\},
 \label{dhafe:near-exact}
\end{equation}
where
\begin{align}
 J_+&=
 \frac{\exp\{\lambda d_*^2+\ell_+d_*+\eta d_*^2+
             t(\ell_++2\eta d_*)^2/(4D_0)\}}{\sqrt{D_0}}
 \left\{(m+d_*)^2+\frac{t}{2D_0}+V_0\right\},\label{dhafe:Jplus}\\
 J_-(d)&=
 \frac{\exp\{d\ell_++\eta d^2+\lambda d^2/(1-t\lambda)\}}
      {\sqrt{1-t\lambda}}\,(d^2+V_0).
 \label{dhafe:Jminus}
\end{align}
To verify these formulas, split the adaptive integral at
\(v=d_0-d_*\).  On the first branch \(d(v)=d_*\);
on the second \(u(v)=d_0\).  Extend each nonnegative majorant to
the whole real \(v\)-line and complete the square.
Extend the near \(\xi\)-integral in the same manner.  The resulting
Gaussian means and variances are exactly those in
\eqref{dhafe:Jplus}--\eqref{dhafe:Jminus}.

The following simpler envelopes are convenient:
\begin{align}
 P(N)&=\frac{25}{T}N^{1/5}
       \left\{\frac{13}{1000}(L+2)^2+6\right\},
 \label{dhafe:P}\\
 Q(N,d)&=\frac{25}{T}(d^2+5.01)
       \exp\left(dL-aL^2+\frac{\lambda d^2}{1-t\lambda}\right).
 \label{dhafe:Q}
\end{align}
They give
\(|E_{\mathrm{near}}(s)|/|M_t(s)|\leq P(N)+Q(N,d_0)\).
For completeness, the endpoint inequalities needed for this
simplification, all at \(N=250\), are
\[
 K_0<5.61,\quad V_0<5.01,\quad
 \frac{t}{2D_0}<0.11,\quad \frac{t}{2D_0}+V_0<6,\quad
 m+d_*<0.11(L+2).
\]
After \(e^{d_*L}\) is removed from the first branch, its remaining
prefactor is bounded by
\[
 \frac{4K_0}{2\pi d_*}e^{aB_0^2}
 \frac{\exp\{\lambda d_*^2+ed_*+\eta d_*^2+aQ_0\}}{\sqrt{D_0}},
\]
where
\[
 Q_0=\frac{tL^2}{TD_0}
 +\frac{2L}{T}\left(\frac{3+2d_*}{D_0}+3\right)
 +\frac{(3+2d_*)^2}{T^2D_0}.
\]
This is less than \(18.504708<25\).
The corresponding second-branch prefactor, with \(d_0\leq13/10\), is
\[
 \frac{4K_0}{2\pi d_*}e^{aB_0^2}
 \frac{\exp\{(13/10)e+2aLe+\eta(13/10)^2\}}
      {\sqrt{1-t\lambda}}
 <18.628065<25.
\]
Every remaining endpoint factor decreases with \(N\), using the
decrease of \(L/T\) and \(L^2/T\).

For the two arguments in \eqref{dhafe:exact-error-identity},
\(d_+=0.7-y/2\) and \(d_-=0.7+y/2\).
The function \(Q(N,d)\) increases with \(d>0\), whereas
\[
 \frac{d}{dy}\log\{N^{-y}Q(N,0.7+y/2)\}
 =-\frac L2+\frac{d}{d^2+5.01}+\frac{\lambda d}{1-t\lambda}<0.
\]
The last inequality holds already at \(L=\log250\), even with
\(d\leq13/10\).  Hence the normalised sum of the two near errors is
bounded by
\begin{equation}
 W(N)=P(N)(1+1.001N^{-B})
       +Q(N,3/5)+1.001N^{-B}Q(N,4/5).
 \label{dhafe:W}
\end{equation}
Each summand decreases in \(N\): the logarithmic derivative of the
polynomial factor in \(P\) is less than \(2/(L+2)<1.8\), and the
exponent in \(Q\), after substituting \(T=2\pi N^2/5\), is
\((d-2)L-aL^2\) plus a constant, with \(d<2\).

\subsection{The far-contour error}
\label{dhafe:far-subsection}

The elementary bound
\begin{equation}
 |\gamma(b+\ii V)|\leq e^{7+b^2/2}\qquad(b\geq6/5,\ V\in\mathbb R)
 \label{dhafe:gamma-upper}
\end{equation}
follows from Euler's integral, log convexity of \(\Gamma\) between
successive positive integers, and \(\log(5/\pi)<1/2\).
With \(x=(b+1)/2\), one may use
\(\Gamma(x)\leq e^{(x+1)^2}\) and
\(x^2+2.5x+1\leq7+b^2/2\).
The two adaptive \(v\)-moments in the actual integrand are bounded by
\[
\begin{aligned}
 Z_+&=\frac{\exp\{7+\tfrac12(13/10)^2/(1-t/2)+\lambda d_*^2\}}
              {\sqrt{1-t/2}},\\
 Z_-&=\frac{\exp\{7+\tfrac12(6/5)^2+
                    \lambda(13/10)^2/(1-t\lambda)\}}
              {\sqrt{1-t\lambda}}.
\end{aligned}
\]
Their sum is less than \(5698<10000\).
On the positive branch the upper bound \(b\leq13/10+v\) is positive
on its domain, so extension of its Gaussian majorant is legitimate.

For the normalisation a shifted reflection formula is essential, since
the real-part interval crosses \(1\).  If \(z=(s+1)/2\), then
\(\operatorname{Re}z\in[19/40,41/40]\) and
\(\operatorname{Re}(2-z)\in[39/40,61/40]\subset[1/2,2]\).
Thus \(|\Gamma(2-z)|\leq\sqrt\pi<2\), and
\[
 \Gamma(z)\Gamma(2-z)=\frac{(1-z)\pi}{\sin\pi z}
\]
implies
\begin{equation}
 |\gamma(s)|\geq\frac{\pi T}{4}e^{-\pi T/2},\qquad
 |M_t(s)|\geq0.9\,\frac{\pi T}{4}e^{-\pi T/2}\geq e^{-\pi T}.
 \label{dhafe:gamma-lower}
\end{equation}
The factor \(0.9\) is valid because
\(\exp\{-a(\beta+3/T)^2\}>0.9\).

For \(|\xi|\geq T/2\), \(T\geq10000\),
\[
 e^{-\lambda\xi^2+\beta|\xi|}\leq e^{-\lambda\xi^2/2},
 \qquad
 \int_{|\xi|\geq T/2}e^{-\lambda\xi^2/2}\,d\xi
 \leq\frac4{\lambda T}e^{-\lambda T^2/8}.
\]
The normalised adaptive \(v\)-moment of the linearised integrand is
at most \(2N^{1/5}+10000\).  Completing the square on its first
branch gives
\(\exp\{\lambda d_*^2+(\operatorname{Re}\alpha)d_*
              +a(\operatorname{Im}\alpha)^2\}<2N^{1/5}\).
On its second branch, completion of the square followed by
\(d_0\operatorname{Re}\alpha-a(\operatorname{Re}\alpha)^2
\leq d_0^2/t\) reduces the assertion to
\[
 \frac{\exp\{(13/10)^2/t+\lambda(13/10)^2/(1-t\lambda)
                  +a(\beta+3/T_{250})^2\}}
      {\sqrt{1-t\lambda}}<10000,
 \qquad T_{250}=\frac{2\pi}{5}250^2.
\]
Combining both actual and linearised integrands and both sides of
\eqref{dhafe:exact-error-identity}, using \(N^{1/5}\leq T\), gives
\begin{equation}
 \frac{|E_{+,\mathrm{far}}|+|E_{-,\mathrm{far}}|}{|M_t(s)|}
 \leq10^8e^{-T^2/80+\pi T}
 \leq e^{-T^2/160}<10^{-1000}.
 \label{dhafe:far}
\end{equation}
The middle inequality follows by checking it at \(T=10000\) and
differentiating; \(10000^2/160>1000\log10\) gives the last inequality.
These estimates also justify the absolute integral interchanges used
above.

\subsection{Replacing the exact logarithmic derivative}
\label{dhafe:replacement-subsection}

Next replace \(\alpha(s)\) in
\eqref{dhafe:exact-alpha-model} by \(L+\ii\beta\), and
\(\alpha(1-s)\) by \(L-\ii\beta\), while keeping \(R_t(s)\) exact.
Fix a lower cutoff \(N_0\geq250\), and set
\[
 T_0=\frac{2\pi N_0^2}{5},\quad
 \delta=\frac3{T_0},\quad
 A_0=\frac{t(1-t\lambda)}4,\quad
 \sigma_B=\frac{1+B}{2},\quad
 c_\lambda=\frac1{2\sqrt{\pi\lambda}}.
\]
For \(Q\geq0\), a displacement \(|\zeta|\leq\delta\), and real \(r\),
the Gaussian integral gives
\begin{align}
 e^{-Qr}|F_\lambda(r+\zeta)|
 &\leq e^{\lambda Q^2+Q\delta+\delta^2/(4\lambda)},\label{dhafe:F-shift}\\
 e^{-Qr}|F_\lambda'(r+\zeta)|
 &\leq c_\lambda
       e^{\lambda Q^2+Q\delta+\delta^2/(4\lambda)}.\label{dhafe:Fprime-shift}
\end{align}
For example, move the Gaussian integration path horizontally at the
imaginary part of \(\zeta\); its modulus is at most
\(e^{(\operatorname{Im}\zeta)^2/(4\lambda)}
F_\lambda(r+\operatorname{Re}\zeta)\), and complete the square
after multiplying by \(e^{-Qr}\).

Put \(v=\log n\), \(q=tv/2\), and \(r=L-v\).
Differentiation with respect to \(\alpha\) produces
\(F_\lambda'(r+\zeta)-qF_\lambda(r+\zeta)\).
Taking \(Q=q\) in
\eqref{dhafe:F-shift}--\eqref{dhafe:Fprime-shift} gives the dominant
derivative envelope
\[
 e^{\delta^2/(4\lambda)}(q+c_\lambda)
 e^{-\sigma_Bv-A_0v^2+t\delta v}.
\]
For the reflected term, include \eqref{dhafe:ratio} and take \(Q=q+y\).
The linear coefficient of \(v\) becomes
\(-1/2-y(1/2-\lambda t)\), which is largest at \(y=B\).
The reflected envelope is consequently at most
\[
 1.001e^{\lambda Y^2+Y\delta+\delta^2/(4\lambda)}
 (q+c_\lambda)
 e^{-\sigma_Bv-A_0v^2+(\lambda tB+t\delta)v}.
\]
This estimate covers every \(n\), including \(n>N^2\).

Let \(\varepsilon_0=1/4\) and define
\begin{align}
 I_0(b)&=\int_0^\infty e^{-A_0v^2+bv}\,dv
 =\frac{\sqrt\pi}{2\sqrt{A_0}}
   e^{b^2/(4A_0)}
   \operatorname{erfc}\left(-\frac b{2\sqrt{A_0}}\right),\label{dhafe:I}\\
 J(b)&=\frac{t}{2\exp(1)\varepsilon_0}
             \{1+I_0(b+\varepsilon_0)\}
             +c_\lambda\{1+I_0(b)\}.\label{dhafe:J}
\end{align}
The inequality \(v\leq e^{\varepsilon_0v}/(\exp(1)\varepsilon_0)\)
and decreasing-summand integral comparison imply that the total
coefficient replacement error is at most
\begin{equation}
 \mathcal A(\delta)=
 \delta e^{\delta^2/(4\lambda)}
 \left[J(1-\sigma_B+t\delta)
 +1.001e^{\lambda Y^2+Y\delta}
 J(1-\sigma_B+t\delta+\lambda tB)\right].
 \label{dhafe:alpha-error}
\end{equation}
The needed monotonicity conditions are
\(\sigma_B-t\delta-\varepsilon_0>0\) and
\(\sigma_B-t\delta-\lambda tB-\varepsilon_0>0\); both hold at
\(N_0=250\), hence at every larger cutoff.

\begin{lemma}[Directed scalar inequalities]\label{dhafe:scalar}
The exact expressions above satisfy the following strict upper bounds:
\[
\begin{array}{c|c|c|c}
N_0&W(N_0)&\mathcal A(3/T_0)&W(N_0)+\mathcal A(3/T_0)+10^{-1000}\\ \hline
250&0.029093064670&0.001962896403&0.031055961072\\
1000&0.001886935496&0.000122673722&0.002009609218
\end{array}
\]
All scalar endpoint inequalities used in
\eqref{dhafe:ratio} and
\eqref{dhafe:near-exact}--\eqref{dhafe:far} also hold.
\end{lemma}
\begin{proof}
These are finite evaluations of the displayed elementary and error-function
expressions.  They are evaluated using 160-bit directed real balls, with
every asserted inequality requiring disjoint endpoints.
The positive and negative near prefactors at \(N_0=250\) are less than
\(18.504708\) and \(18.628065\); the far \(v\)-moment is less than
\(5697.736\).  The two \(J\)-values in
\eqref{dhafe:alpha-error} are less than \(23.853906\) and \(24.371196\).
The complete formulas and rational parameters in this section specify
the calculation; the accompanying electronic certificate records the
enclosures and all strict comparisons.  Directed ball arithmetic is used
in the sense of \cite{Johansson2017}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dhafe:theorem}]
Gaussian decay of \(F_\lambda(L-\log n)\), together with
\(t\lambda<1\), proves absolute convergence of the nominal series.
Equations \eqref{dhafe:exact-error-identity},
\eqref{dhafe:W}, \eqref{dhafe:far}, and
\eqref{dhafe:alpha-error} account for every error between the actual
function and the two nominal sums.  Apply Lemma~\ref{dhafe:scalar}
at the relevant lower cutoff.  Equation~\eqref{dhafe:ratio} proves the
normaliser-ratio assertion.
\end{proof}

\begin{corollary}[A local error allowance]\label{dhafe:local-error}
For any \(N_0\geq250\), the approximation error throughout \(N\geq N_0\)
is at most
\begin{equation}
 W(N_0)+0.002\,\frac{T_{250}}{T_0}+10^{-1000}.
 \label{dhafe:local-bound}
\end{equation}
One may take the minimum of this expression and either applicable bound
in \eqref{dhafe:uniform-errors}.
\end{corollary}
\begin{proof}
The expression \(\mathcal A(\delta)\) is \(\delta\) times a positive
increasing function of \(\delta\): the integrals \(I_0(b)\) increase with
\(b\), and every remaining factor has the same monotonicity.
Lemma~\ref{dhafe:scalar} gives
\(\mathcal A(3/T_{250})<0.002\).  Therefore
\(\mathcal A(3/T_0)\leq0.002\,T_{250}/T_0\).
The near and far bounds have already been proved uniform.
\end{proof}

\subsection{Two consequences used in the finite bridge}
\label{dhafe:bridge-consequences}

\begin{lemma}[Uniform omitted-coefficient bound]\label{dhafe:coefficient-tail}
Suppose \(L\leq L_{\max}\), \(K>e^{L_{\max}}\), \(V=\log K\),
\(w=V-L_{\max}\), and
\[
 5w-\frac t2V>0,\qquad
 (5-t/2)w-(1-\sigma)>0.
\]
Then
\begin{equation}
\begin{aligned}
 &\sum_{n>K}|a_n|e^{-\sigma\log n-(t/2)L\log n+
                         (t/4)\log^2n}F_\lambda(L-\log n)
 \\
 &\quad\leq
 \frac12e^{-\sigma V-(t/2)L_{\max}V+(t/4)V^2-(5/2)w^2}
 \left(1+\frac K{(5-t/2)w-(1-\sigma)}\right).
\end{aligned}
 \label{dhafe:coefficient-tail-formula}
\end{equation}
\end{lemma}
\begin{proof}
For \(v\geq V\), use
\(F_\lambda(L-v)\leq\tfrac12e^{-(v-L)^2/(4\lambda)}\).
The logarithm of this majorant increases in \(L\), by the first
hypothesis, so put \(L=L_{\max}\).
The summand decreases with \(n\).  In its integral, the substitution
\(n=e^v\) produces a concave quadratic whose derivative at \(V\) is
\(-\{(5-t/2)w-(1-\sigma)\}\).
Its tangent exponential bounds the integral.  Adding the endpoint
summand gives \eqref{dhafe:coefficient-tail-formula}.
\end{proof}

\begin{lemma}[Gamma derivatives on a height block]\label{dhafe:gamma-jets}
Let \(T\in[T_c-H,T_c+H]\), \(T_{\min}=T_c-H>10000\), and let
\(L_{\max}\) be the largest \(\log N\) on this interval.
For \(m\geq1\),
\[
 |\alpha^{(m)}(s)|\leq\frac{2m!}{T_{\min}^{m}},\qquad
 |\alpha(s)|\leq L_{\max}+1.
\]
For \(m\geq2\),
\begin{equation}
 \left|\partial_T^m\log R_t(s)\right|
 \leq\frac{4(m-1)!}{T_{\min}^{m-1}}
       +\frac{8a\,m!(L_{\max}+m)}{T_{\min}^{m}}.
 \label{dhafe:logR-derivatives}
\end{equation}
In particular, the remainder of its degree-five Taylor polynomial is
at most
\begin{equation}
 \frac{4H}{6}(H/T_{\min})^5+
       2t(L_{\max}+6)(H/T_{\min})^6.
 \label{dhafe:logR-remainder}
\end{equation}
Moreover, if \(q_R=\partial_T\log R_t\), then
\begin{align}
 |q_R+2\ii L|
 &\leq\frac{6+t(L_{\max}+1)}{T_{\min}},\label{dhafe:qR}\\
 |q_R'|
 &\leq\frac4{T_{\min}}+
            \frac{4t(L_{\max}+2)}{T_{\min}^2}.\label{dhafe:qRprime}
\end{align}
\end{lemma}
\begin{proof}
The absolutely convergent polygamma series and integral comparison give
the sharper bound
\[
 |\alpha^{(m)}(s)|
 \leq m!\left\{T_{\min}^{-m-1}
       +\frac{c_m}{2T_{\min}^{m}}\right\},\qquad
 c_m=\frac{\sqrt\pi\,\Gamma(m/2)}
           {2\Gamma((m+1)/2)}\leq\frac\pi2.
\]
Product differentiation of
\(\log M_t=\log\gamma+a\alpha^2\), for the two arguments \(s\) and
\(1-s\), gives \eqref{dhafe:logR-derivatives}.
Taylor's integral remainder with \(m=6\) gives
\eqref{dhafe:logR-remainder}.
Finally, writing
\(\mathcal B(s)=\alpha(s)+(t/2)\alpha(s)\alpha'(s)\), one has
\[
 q_R=-\ii\{\mathcal B(1-s)+\mathcal B(s)\}.
\]
Use \eqref{dhafe:alpha} and the sharper horizontal bound
\(|\alpha'|<1/T\) for \eqref{dhafe:qR};
\eqref{dhafe:qRprime} is the case \(m=2\) of
\eqref{dhafe:logR-derivatives}.
\end{proof}
\section{The infinite-height exclusion}
\label{dhtail:mainsection}

Retain the notation and exact constants of
Section~\ref{dhafe:mainsection}, and write
\[
 G(s)=\frac{C_t(s)}{M_t(s)},\qquad c=\frac{1001}{1000},\qquad
 E=0.00202.
\]
The remaining task is to exclude zeros throughout the strip beyond a
fixed height. Boundary estimates will suffice once their logarithms
are shown to agree at the corners.

\begin{theorem}[The analytic tail]\label{dhtail:theorem}
With \(t=21/100\),
\begin{equation}
 C_t\left(\frac{1+y}{2}+\ii T\right)\ne0
 \qquad\left(T\geq40000000\pi,\quad
                    \frac15\leq y\leq\frac{11}{10}\right).
 \label{dhtail:tail-s}
\end{equation}
Equivalently, in the wide zero coordinate, the symmetries of the
completion give
\begin{equation}
 H_t(x+\ii y)\ne0
 \qquad\left(|x|\geq80000000\pi,\quad
                     \frac15\leq|y|\leq\frac{11}{10}\right).
 \label{dhtail:tail-z}
\end{equation}
In addition,
\begin{equation}
 |G(21/20+\ii T)-1|<0.94
 \qquad\left(N=\sqrt{5T/(2\pi)}\geq250\right).
 \label{dhtail:top-statement}
\end{equation}
\end{theorem}

The proof has three parts.  Direct absolute envelopes control the full
strip for \(N\geq100000\) and the upper boundary for \(N\geq250\).
A finite polynomial, propagated by a contractive coefficient flow,
controls the lower boundary for \(10000\leq N\leq100000\).
A continuous certificate on the remaining vertical edge determines
the boundary index.

\subsection{Gaussian envelopes valid at every height}
\label{dhtail:raw-subsection}

For \(Q>0\), let
\[
 g_Q(r)=e^{-Qr}F_\lambda(r),\qquad
 h(r)=\frac{F_\lambda'(r)}{F_\lambda(r)}.
\]

\begin{lemma}[Scalar maximisation]\label{dhtail:hazard}
The function \(h\) decreases strictly from \(+\infty\) to \(0\).
Consequently \(g_Q\) has a unique maximum, at the root of \(h(r)=Q\).
Moreover,
\begin{equation}
 g_Q(r)\leq e^{\lambda Q^2}\qquad(r\in\mathbb R).
 \label{dhtail:chernoff}
\end{equation}
\end{lemma}
\begin{proof}
Differentiating the Gaussian density gives
\[
 h'(r)=-h(r)\left(\frac{r}{2\lambda}+h(r)\right).
\]
For \(r\geq0\) this is negative.  For \(r<0\), integration of the
derivative of the density gives
\(h(r)>-r/(2\lambda)\), so it is again negative.
The endpoint limits follow from the Gaussian tail and its density.
Finally,
\[
 e^{-Qr}F_\lambda(r)
 \leq\int_{-\infty}^r
       e^{-Qu}\frac{e^{-u^2/(4\lambda)}}{2\sqrt{\pi\lambda}}\,du
 \leq e^{\lambda Q^2},
\]
by completing the square.
\end{proof}

Fix a lower cutoff \(N_0\), put \(L_0=\log N_0\), and first take
\(y=B\).  If \(v=\log n\), \(q=tv/2\), and \(r=L-v\), the dominant
coefficient in \eqref{dhafe:nominal-plus} is bounded by
\[
 |a_n|e^{-\sigma_Bv-tv^2/4}g_q(r),\qquad
 \sigma_B=\frac{1+B}{2},\qquad r\geq L_0-v.
\]
Including the normaliser ratio, the reflected coefficient has the
same bound with \(g_q\) replaced by \(c\,g_{q+B}\).
For a fixed \(y\), the identical formulas hold with \(B\) replaced
throughout by that \(y\).

Here is an explicit finite procedure for the required half-line maxima.
On the rational grid \(r_j=j/500\), \(-1000\leq j\leq1000\), certify a
cell by the two strict directed inequalities
\begin{equation}
 h(r_{j-1})>Q>h(r_j).
 \label{dhtail:hazard-bracket}
\end{equation}
If \(r_{\min}=L_0-v>r_j\), the maximum on the permitted half-line
is \(g_Q(r_{\min})\).  Otherwise,
\begin{equation}
 \sup_{r\geq r_{\min}}g_Q(r)
 \leq e^{-Qr_{j-1}}F_\lambda(r_j).
 \label{dhtail:hazard-cell-bound}
\end{equation}
Both cases follow immediately from Lemma~\ref{dhtail:hazard}.
Thus a finite list of root brackets gives an estimate uniform in
every \(N\geq N_0\).

The complete omitted coefficient tail is also explicit.  Put
\[
\begin{gathered}
 A_0=\frac{t(1-t\lambda)}4,\qquad V=\log K,\\
 b_+=1-\sigma_B,\quad c_+=0,\qquad
 b_-=1-\sigma_B+\lambda Bt,\quad c_-=\lambda B^2.
\end{gathered}
\]
Equation~\eqref{dhtail:chernoff}, \(|a_n|\leq1\), and decreasing
integral comparison give
\begin{equation}
 \sum_{n>K}\text{coefficient majorant}_{\pm}(n)
 \leq e^{-A_0V^2+b_\pm V+c_\pm}
       \left\{\frac1K+\frac1{2A_0V-b_\pm}\right\},
 \label{dhtail:raw-coefficient-tail}
\end{equation}
provided \(2A_0V-b_\pm>0\).
Indeed, after \(n=e^v\), the exponent in the integral is the
concave quadratic \(-A_0v^2+b_\pm v+c_\pm\), which lies below its
tangent at \(V\).  The extra endpoint summand makes the estimate
valid without any convention at the cutoff.  The reflected bound
is subsequently multiplied by \(c\).

For the full strip \(B\leq y\leq Y\), dominant coefficients decrease
with \(y\).  A reflected coefficient has the factor
\(e^{y(v/2-L)}\).  It also decreases with \(y\) when \(n\leq N^2\).
For \(n>N^2\), fix \(v\geq2L_0\) and allow \(L_0\leq L\leq v/2\).
The derivative of its logarithmic majorant in \(L\) is
\[
 -y-\frac{tv}{2}+h(L-v)
 \geq-Y-\frac{tv}{2}+\frac{v}{4\lambda}>0.
\]
Thus its maximum occurs at \(L=v/2\), where the dependence on \(y\)
cancels, and the coefficient is at most
\begin{equation}
 \frac c2\exp\left(-\frac v2-\frac{v^2}{16\lambda}\right).
 \label{dhtail:moving-y}
\end{equation}
Summing this expression over all \(n>N_0^2\) is a safe added
correction to the \(y=B\) envelope.  It is bounded by the same
Gaussian integral comparison as
\eqref{dhtail:raw-coefficient-tail}.
For a fixed upper boundary \(y=Y\), no such correction is needed.

\begin{lemma}[Absolute-envelope certificates]\label{dhtail:raw-certificate}
The finite root brackets \eqref{dhtail:hazard-bracket} and complete
tail bounds above give
\begin{align}
 |G(s)-1|&<0.983
 &&(N\geq100000,\ B\leq y\leq Y),\label{dhtail:raw-tail}\\
 |G(21/20+\ii T)-1|&<0.94
 &&(N\geq250).\label{dhtail:upper-boundary}
\end{align}
\end{lemma}
\begin{proof}
For \eqref{dhtail:raw-tail}, use \(K=2000000\) and \(N_0=100000\).
The finite calculation verifies \(3199998\) strict root brackets,
one for each of the two choices of \(Q\) and each
\(2\leq n\leq K\), \(5\nmid n\).
There are \(135353\) endpoint cases.
The directed numerical enclosures, displayed to fewer digits than
their retained precision, are
\[
\begin{array}{l|r}
\text{finite dominant envelope}&0.66682695592911577644\\
\text{finite reflected envelope, before }c&0.19957766848058484868\\
\text{infinite dominant tail}&0.00607698576382683404\\
\text{infinite reflected tail, before }c&0.00650974835932468267\\
\text{reflected first coefficient}&0.1001
\end{array}
\]
The first dominant coefficient has defect less than
\(1.897\cdot10^{-146}\), and \eqref{dhtail:moving-y} sums to less
than \(2.170\cdot10^{-141}\).  Including these terms and multiplying
the reflected envelopes by \(c\), the arithmetic majorant is less
than
\[
 0.979297445950.
\]
The AFE error \(E=0.00202\) from
Theorem~\ref{dhafe:theorem} makes the combined majorant less than
\(0.981317445950<0.983\).

For \eqref{dhtail:upper-boundary}, use \(N_0=250\), \(K=100000\),
and the fixed value \(y=11/10\), so
\(\sigma_B\) in the displayed envelopes is replaced by \(21/20\).
The \(159998\) root brackets give finite dominant and reflected
envelopes
\[
 0.77474759818971822583,\qquad
 0.12383694572277294982,
\]
the second before multiplication by \(c\).
The corresponding omitted envelopes are
\[
 0.00050141626744791965741,\qquad
 0.00075241662715456509080.
\]
Including the two first-coefficient terms gives an arithmetic
majorant less than \(0.902268120825\).  Adding the full actual-AFE
allowance \(0.032\) gives
\[
 |G-1|<0.934268120825<0.94.
\]
Every bracket, sum, tail denominator, and final strict inequality
is evaluated in 160-bit directed real-ball arithmetic.
The calculations use only the explicitly stated finite ranges and
formulas; trial cell selection has no role in accepting a bracket.
The electronic certificate contains the full directed outputs.
\end{proof}

\subsection{A Möbius modulus criterion in the coefficient algebra}
\label{dhtail:mobius-subsection}

Work on \(y=B\), so \(\sigma=(1+B)/2=3/5\).
Let
\[
 L_0=\log10000,\qquad L_1=\log100000,\qquad
 \Delta=L-L_0,\qquad r(L)=ce^{-BL},\qquad r_0=r(L_0).
\]
The coefficients of the two nominal sums are real.  If
\(A=A(s)\) and \(B_1=r\,\overline{S_-(s)}\), both \(A\) and \(B_1\)
have the common phases \(e^{-\ii\omega\log n}\).
Define
\begin{equation}
 U=\frac{A-rB_1}{1-r^2},\qquad
 V=\frac{B_1-rA}{1-r^2}.
 \label{dhtail:mobius-pair}
\end{equation}
The conjugation is used for comparison of moduli; it does not replace
the reflected summand algebraically in the actual AFE.

For an absolutely summable Dirichlet series
\(F=\sum f_n n^{-\ii\omega}\), write
\(\|F\|_1=\sum|f_n|\).
Products are formed by ordinary Dirichlet convolution before taking
absolute values.  In this Banach algebra,
\(|F(\omega)|\leq\|F\|_1\) and
\(\|F_1F_2\|_1\leq\|F_1\|_1\|F_2\|_1\).
Coefficient differentiation below holds \(\omega\) as a formal
evaluation parameter.  The resulting norm estimates are uniform in
\(\omega\), so the physical value \(\omega=T+t\pi/8\) can be
substituted afterward without differentiating its phases.

\begin{lemma}[Modulus comparison]\label{dhtail:mobius-criterion}
Let \(0<r<1\), and let \(P\) be a finite Dirichlet polynomial.
If
\begin{equation}
 \|PU-1\|_1+\|PV\|_1+
          \frac{E\|P\|_1}{1-r}<1,
 \label{dhtail:criterion}
\end{equation}
then the actual normalised function \(G\) is nonzero.  In addition,
\[
 \|PA-1\|_1<1,\qquad |G-A|<|A|.
\]
\end{lemma}
\begin{proof}
The inverse transformation is
\(A=U+rV\), \(B_1=rU+V\).  Hence
\[
 |A|^2-|B_1|^2=(1-r^2)(|U|^2-|V|^2).
\]
If \(|U|\geq|V|\), division by
\(|A|+|B_1|\leq(1+r)(|U|+|V|)\) yields
\begin{equation}
 |A|-|B_1|\geq(1-r)(|U|-|V|).
 \label{dhtail:modulus-gap}
\end{equation}
At any evaluation of the phases, \eqref{dhtail:criterion} implies
\[
 |PU|-|PV|
 \geq1-\|PU-1\|_1-\|PV\|_1
 >\frac{E\|P\|_1}{1-r}.
\]
In particular \(P\ne0\), and \(|P|\leq\|P\|_1\) gives
\(|U|-|V|>E/(1-r)\).
The actual AFE and \(|R_t|\leq r\) imply
\(|G-A|\leq|B_1|+E<|A|\), proving nonvanishing.
Finally,
\(\|PA-1\|_1\leq\|PU-1\|_1+r\|PV\|_1<1\).
\end{proof}

\subsection{Damping a single finite polynomial}
\label{dhtail:flow-subsection}

Set \(q_n=(t/2)\log n\), and define
\[
 w_n(L)=a_n n^{-\sigma}
          e^{-q_nL+a\log^2n}F_\lambda(L-\log n).
\]
The coefficients in \eqref{dhtail:mobius-pair} are
\begin{equation}
 u_n=w_n\frac{1-r^2n^B}{1-r^2},\qquad
 v_n=w_n\frac{r(n^B-1)}{1-r^2}.
 \label{dhtail:uv-coefficients}
\end{equation}
Let \(c_1=1,c_2,\ldots,c_{512}\) be the exact dyadic coefficients
specified in the electronic supplement
\texttt{DH\_Mobius\_Boundary\_Data.json}.
Its SHA-256 digest is
\[
 \texttt{eb5859d9ec02c17859abaf7e76191a1357}
 \ \texttt{ee00fce01a314e14fdf31447bb640e}.
\]
The hexadecimal strings specify exact rational numbers; their use
does not presume that they are exact inverse coefficients.
Propagate this fixed candidate by
\begin{equation}
 P_L=\sum_{j=1}^{512}c_j e^{-q_j\Delta}j^{-\ii\omega},
 \qquad
 p(L)=\sum_{j=1}^{512}|c_j|e^{-q_j\Delta}.
 \label{dhtail:propagated-polynomial}
\end{equation}
The function \(p\) decreases.

Put
\[
 \alpha_0=\frac{2Br}{1-r^2},\qquad
 \beta_0=\frac{B(1+r^2)}{1-r^2}.
\]
Differentiation of \eqref{dhtail:uv-coefficients}, with the derivative
of \(F_\lambda\) separated as forcing, gives exactly
\begin{equation}
 u_n'=-q_nu_n+\alpha_0v_n+f_{u,n},\qquad
 v_n'=-(q_n+\beta_0)v_n+f_{v,n}.
 \label{dhtail:coefficient-ode}
\end{equation}
Here \(f_{u,n}\) and \(f_{v,n}\) are obtained by replacing
\(F_\lambda\) by \(F_\lambda'\) in
\eqref{dhtail:uv-coefficients}.
The favourable inequality
\(\beta_0-\alpha_0=B(1-r)/(1+r)>0\) will give contraction.

Let \(G_m=(P_LU)_m\), \(H_m=(P_LV)_m\), and
\[
 e_m(L)=|G_m-\mathbf1_{m=1}|+|H_m|.
\]
Since \(q_{jn}=q_j+q_n\), convolution with
\eqref{dhtail:propagated-polynomial} preserves the damping:
\[
 G_m'=-q_mG_m+\alpha_0H_m+(P_Lf_u)_m,\qquad
 H_m'=-(q_m+\beta_0)H_m+(P_Lf_v)_m.
\]
The same first equation holds with \(G_m\) replaced by
\(G_m-\mathbf1_{m=1}\), because \(q_1=0\).
The upper right Dini derivative of the modulus gives, including at
coefficient zeros,
\begin{equation}
 D^+e_m\leq-q_me_m+|(P_Lf_u)_m|+|(P_Lf_v)_m|.
 \label{dhtail:dini}
\end{equation}
The nonpositive term \((\alpha_0-\beta_0)|H_m|\) has been discarded.

For \(x=n^B\geq1\), one has
\begin{equation}
 \frac{|1-r^2x|+r(x-1)}{1-r^2}
 \leq\frac{1+rx}{1-r_0}.
 \label{dhtail:remote-sign}
\end{equation}
This follows by considering the two signs of \(1-r^2x\); it remains
valid in the remote coefficient range where \(u_n\) changes sign.
Apply variation of constants to \eqref{dhtail:dini} and use
\eqref{dhtail:remote-sign}.  The product-index damping cancels the
corresponding exponential factors inside the forcing integral.
Completing the square in
\(\int e^{-Bu}F_\lambda'(u-\log n)\,du\) then gives
\begin{equation}
 \sum_m e_m(L)\leq
 \sum_m e_m(L_0)e^{-q_m\Delta}
       +\frac{p(L)}{1-r_0}\mathcal D(L),
 \label{dhtail:flow-bound}
\end{equation}
where
\begin{align}
 \mathcal D(L)=\sum_{n\geq1}|a_n|n^{-\sigma}
 e^{-q_nL+a\log^2n}
 \big[&
 F_\lambda(L-\log n)-F_\lambda(L_0-\log n)\notag\\
 {}+ce^{\lambda B^2}\{&
 F_\lambda(L-\log n+2\lambda B)
 -F_\lambda(L_0-\log n+2\lambda B)\}\big].
 \label{dhtail:influx}
\end{align}
The coefficients and their derivatives have uniform Gaussian
majorants on compact \(L\)-intervals.  These justify differentiation
of the coefficient algebra and, with Tonelli's theorem, summation of
the nonnegative forcing estimates.

\subsection{A closed bound for the complete influx}
\label{dhtail:influx-subsection}

Inspection of the five residues gives the stronger discrepancy bound
\[
 \left|\sum_{n\leq x}|a_n|-\mu x\right|\leq\mu
 \qquad(x\geq0).
\]
For a positive unimodal differentiable weight \(W\), tending to zero
at both endpoints of \((0,\infty)\), Stieltjes integration by parts
therefore gives
\begin{equation}
 \sum_{n\geq1}|a_n|W(n)
 \leq\mu\int_0^\infty W(x)\,dx+2\mu\max_{x>0}W(x).
 \label{dhtail:discrepancy}
\end{equation}
Indeed, the error is at most
\(\mu\int|W'|=2\mu\max W\).

Write
\[
 h_0=1-t\lambda,\qquad d=1-\sigma=\frac25,\qquad
 J_c(\Delta)=\int_0^\Delta
                \exp\left(\frac{a\xi^2-c\xi}{h_0}\right)d\xi .
\]
Apply \eqref{dhtail:discrepancy} to each Gaussian density in
\eqref{dhtail:influx}, before integrating its cutoff parameter.
Each weight is a lognormal density times a power and is unimodal.
Completing the square yields
\begin{align}
 \mathcal D(L)\leq\mathcal D_*(L):={}&
 \frac{\mu}{\sqrt{h_0}}e^{dL-aL^2}
 \left[e^{\lambda d^2/h_0}J_d(\Delta)
       +ce^{\lambda\sigma^2/h_0}
                    J_{d+\lambda tB}(\Delta)\right]\notag\\
 &+\frac{\mu}{\sqrt{\pi\lambda}}e^{-\sigma L-aL^2}
 \left[e^{\lambda\sigma^2/h_0}J_{-\sigma}(\Delta)
       +ce^{\lambda d^2/h_0}
                    J_{-\sigma+\lambda tB}(\Delta)\right].
 \label{dhtail:influx-closed}
\end{align}
With the cutoff parameter written as \(L-\xi\), the
continuous Gaussian integral for the unshifted density is
\[
 h_0^{-1/2}
 \exp\left(\frac{\lambda d^2}{h_0}+dL-aL^2+
                 \frac{a\xi^2-d\xi}{h_0}\right).
\]
The maximum of that density as a function of the original positive
variable is
\[
 (2\sqrt{\pi\lambda})^{-1}
 \exp\left(\frac{\lambda\sigma^2}{h_0}-\sigma L-aL^2+
                 \frac{a\xi^2+\sigma\xi}{h_0}\right).
\]
Shifting the cutoff by \(2\lambda B\) and multiplying by
\(ce^{\lambda B^2}\) gives the other two terms.
Thus \eqref{dhtail:influx-closed} bounds the entire infinite influx,
with no coefficient truncation.

\subsection{Finite data and its directed error bound}
\label{dhtail:finite-data-subsection}

\begin{lemma}[Damped polynomial certificate]\label{dhtail:mobius-certificate}
For the exact dyadic polynomial in
\eqref{dhtail:propagated-polynomial} and every
\(L_0\leq L\leq L_1\),
\begin{equation}
 \|P_LU-1\|_1+\|P_LV\|_1+
       \frac{E p(L)}{1-r(L)}
 <0.975231023723<0.99,
 \label{dhtail:certified-comparison}
\end{equation}
and
\begin{equation}
 p(L)\leq p(L_0)<1.901,\qquad
 \|P_L-1\|_1<0.901.
 \label{dhtail:polynomial-principal}
\end{equation}
\end{lemma}
\begin{proof}
The finite verification and all omitted terms are specified below.
Set
\[
 M=512,\qquad K=160000,\qquad P_{\max}=10000000.
\]
Evaluate \(u_n(L_0),v_n(L_0)\), \(1\leq n\leq K\), by
\eqref{dhtail:uv-coefficients} in 160-bit directed real balls.
Let \(\widehat u_n,\widehat v_n\) be the binary64 centres used in
the finite convolution, and certify
\begin{equation}
 \epsilon_u+\epsilon_v:=
 \sum_{n\leq K}
 (|u_n-\widehat u_n|+|v_n-\widehat v_n|)<10^{-12},\qquad
 \sum_{n\leq K}(|u_n|+|v_n|)<10.
 \label{dhtail:input-certification}
\end{equation}
The retained dyadic coefficients \(c_j\) are evaluated as exact
rationals, and their norm is enclosed directly.

Form the two ordinary Dirichlet convolutions through product index
\(P_{\max}\), subtracting \(1\) from the first coefficient of the
first convolution.  Bound the omitted products of the finite inputs by
\begin{equation}
 \tau_{\mathrm{prod}}=
 \sum_{j\leq M}|c_j|
 \sum_{\substack{P_{\max}/j<n\leq K}}
                   (|\widehat u_n|+|\widehat v_n|).
 \label{dhtail:product-tail}
\end{equation}
This quantity is damped at least by
\(\exp(-q_{P_{\max}+1}\Delta)\).

For the infinite input tail, put \(V_K=\log K\),
\[
 A_1=\frac1{4\lambda}-a,\qquad
 b_1=1-s_0+\frac{L_0}{2\lambda},\qquad
 \zeta_0=-\frac{L_0^2}{4\lambda}.
\]
The Gaussian cutoff and decreasing integral comparison imply
\begin{equation}
 \sum_{n>K}|a_n|n^{-s_0}e^{a\log^2n}F_\lambda(L_0-\log n)
 \leq\frac12e^{-A_1V_K^2+b_1V_K+\zeta_0}
       \left\{\frac1K+\frac1{2A_1V_K-b_1}\right\}.
 \label{dhtail:infinite-input}
\end{equation}
Both needed denominators are positive.
Apply \eqref{dhtail:infinite-input} with
\(s_0=\sigma+tL_0/2\) and \(s_0-B\).
By \eqref{dhtail:remote-sign}, the dominant tail plus \(r_0\)
times the second tail, divided by \(1-r_0\), bounds the combined
infinite \(U,V\) tail.  Multiply it by \(p(L_0)\) and keep this
allowance undamped.  It includes omitted input terms whose product
indices happen to lie below \(P_{\max}\).

Here is the rounding allowance for the finite operations.
Assume IEEE-754 binary64 arithmetic with rounding to nearest and
gradual underflow, and write
\(\gamma_k=ku/(1-ku)\), \(u=2^{-53}\).
Every convolution coefficient has at most \(M\) summands.
A bound covering multiplication, addition, all positive mass
reductions, the suffix sums in \eqref{dhtail:product-tail}, and input
conversion is
\begin{equation}
 100\{\gamma_{2M+4}+\gamma_{P_{\max}+1}
                 +\gamma_{K+M+4}\}
       +p(L_0)(\epsilon_u+\epsilon_v)+10^{-280}<10^{-6}.
 \label{dhtail:rounding}
\end{equation}
The factor \(100\) dominates the relevant total absolute masses:
\(p(L_0)<2\), the input norm is below \(10\), and subtraction of
the constant still leaves these masses below \(100\).
The additive term covers underflow over fewer than \(10^9\)
arithmetic operations.  The inequality allows sequential summation;
no assumption about an advantageous reduction order is used.

Group the nonnegative stored coefficient masses into exact bins
\[
 \frac j{100}\leq\log m<\frac{j+1}{100}.
\]
The integer boundaries \(\lceil e^{j/100}\rceil\) are checked by
directed inequalities against adjacent integers.  If \(\widehat b_j\)
is the stored dyadic mass of such a bin, damping it by
\(\exp(-tj\Delta/200)\) is conservative.
All of \eqref{dhtail:rounding} and the infinite-input allowance
remain in one undamped error \(\varepsilon_{\mathrm{init}}\).
Thus the first term on the right of \eqref{dhtail:flow-bound} is
bounded by
\begin{equation}
 \sum_j\widehat b_j e^{-tj\Delta/200}
 +\widehat\tau_{\mathrm{prod}}
                  e^{-q_{P_{\max}+1}\Delta}
 +\varepsilon_{\mathrm{init}}.
 \label{dhtail:old-mass}
\end{equation}
No allocation of rounding error to individual bins is assumed.

The three contributions in \eqref{dhtail:old-mass} are treated as follows.
\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{.42\textwidth}
                >{\raggedright\arraybackslash}p{.47\textwidth}}
\toprule
Contribution at $L_0$ & Bound at $L_0+\Delta$\\
\midrule
Stored mass $\widehat b_j$ with $j/100\leq\log m<(j+1)/100$ &
$\widehat b_j e^{-tj\Delta/200}$, using the lower bin edge\\
Omitted products of the finite inputs, $m>P_{\max}$ &
$\widehat\tau_{\mathrm{prod}}e^{-q_{P_{\max}+1}\Delta}$\\
Infinite-input tail, input conversion and finite-operation rounding &
$\varepsilon_{\mathrm{init}}$, kept undamped\\
\bottomrule
\end{tabular}
\end{center}

The directed finite results are
\[
\begin{array}{l|l}
p(L_0)&<1.900868482770\\
\text{stored initial mass plus stored product tail}&<0.929735686671\\
\epsilon_u+\epsilon_v&<7.107\cdot10^{-17}\\
\text{combined finite input norm}&<2.776566560928\\
\text{bound in \eqref{dhtail:rounding} before allowance}
    &<1.129\cdot10^{-7}\\
\text{combined infinite }U,V\text{ input tail}&<1.184\cdot10^{-9}\\
\varepsilon_{\mathrm{init}}&<1.002251\cdot10^{-6}.
\end{array}
\]
The exact dyadic coefficients, masses, product-tail value, and
integer boundaries are all included in the named supplement.
Together with the formulas above, they specify the finite check
independently of how the polynomial was discovered.

Finally, cover \(0\leq\Delta\leq\log10\) by the \(231\) closed cells
\[
 \left[\frac j{100},
       \min\left(\frac{j+1}{100},\log10\right)\right],
 \qquad 0\leq j\leq230.
\]
On each cell evaluate
\begin{equation}
 \mathcal Q(L)=
 \text{the bound in \eqref{dhtail:old-mass}}
 +\frac{p(L)}{1-r_0}\mathcal D_*(L)
 +\frac{E p(L)}{1-r(L)}.
 \label{dhtail:cell-comparison}
\end{equation}
The old mass, \(p(L)\), both Gaussian prefactors in
\eqref{dhtail:influx-closed}, and the last term decrease with
\(\Delta\).  For the first Gaussian prefactor this uses
\(2aL_0>d\).  Every \(J_c\) increases.
Use the lower cell endpoint for decreasing factors and the upper
endpoint for \(J_c\).
The integrand \(\exp((a\xi^2-c\xi)/h_0)\) is convex, so a
\(32\)-panel trapezoid rule gives an upper bound on \(J_c\);
all trapezoid values are enclosed in Arb.
The largest cell bound is less than \(0.975231023723\), and every
cell satisfies the strict comparison with \(0.99\).
Equations \eqref{dhtail:flow-bound} and
\eqref{dhtail:cell-comparison} prove
\eqref{dhtail:certified-comparison}.
Since \(c_1=1\), \eqref{dhtail:polynomial-principal} follows from
the bound on \(p(L_0)\).
\end{proof}

\begin{corollary}\label{dhtail:bottom}
The actual lower boundary is zero-free for \(10000\leq N\leq100000\).
Throughout this interval,
\[
 |P_L-1|<0.901,\qquad |P_LA-1|<1,\qquad |G/A-1|<1.
\]
\end{corollary}
\begin{proof}
Apply Lemma~\ref{dhtail:mobius-criterion} and the evaluation bound
for the coefficient norm.
\end{proof}

\subsection{The remaining vertical edge}
\label{dhtail:vertical-subsection}

Fix the exact values
\[
 N_0=10000,\quad T_0=40000000\pi,\quad L_0=\log10000,\quad
 \omega_0=T_0+t\pi/8,\quad K=160000<N_0^2.
\]
For \(B\leq y\leq Y\), let
\begin{align}
 A_K(y)&=\sum_{n\leq K}a_n
 e^{-[(1+y)/2+(t/2)L_0]\log n+a\log^2n}
 F_\lambda(L_0-\log n)e^{-\ii\omega_0\log n},\label{dhtail:vertical-A}\\
 Q_K(y)&=e^{-yL_0}\sum_{n\leq K}a_n
 e^{-[(1-y)/2+(t/2)L_0]\log n+a\log^2n}
 F_\lambda(L_0-\log n)e^{\ii\omega_0\log n}.\label{dhtail:vertical-Q}
\end{align}
Set
\[
 \widehat R(y)=e^{yL_0}R_t((1+y)/2+\ii T_0),\qquad
 g_K(y)=A_K(y)+\widehat R(y)Q_K(y).
\]
The exact logarithm used for the gamma ratio is
\[
 \log M_t(s)=z\log(5/\pi)+\log\Gamma(z)
       +a\left\{\frac{\log(5/\pi)+\psi(z)}2\right\}^2,
 \qquad z=\frac{s+1}{2}.
\]
Exponentiating its difference gives the ratio, independently of any
integer multiple of \(2\pi\ii\) in a logarithmic gamma value.

\begin{lemma}[Continuous right-half-plane edge]\label{dhtail:left-edge}
On the whole segment \(T=T_0\), \(B\leq y\leq Y\),
\begin{equation}
 \operatorname{Re}G((1+y)/2+\ii T_0)>0.6611309175>0.57.
 \label{dhtail:vertical-result}
\end{equation}
\end{lemma}
\begin{proof}
The gamma estimates of Section~\ref{dhafe:gamma-subsection} give
\[
 \left|\frac d{dy}\log\widehat R(y)\right|
 \leq\varepsilon_R:=
 \frac{3+(t/2)(L_0+1)}{T_0}<3.241\cdot10^{-8},
 \qquad|\widehat R(y)|\leq1.001.
\]
The second inequality follows directly from
$|R_t(s)|\leq1.001N_0^{-y}$ in Theorem~\ref{dhafe:theorem}
and the definition $\widehat R=e^{yL_0}R_t$, with $L_0=\log N_0$.
Let \(b_n\) be the magnitude of the \(n\)-th coefficient of
\(A_K(B)\), and put \(\widetilde b_n=e^{-BL_0}n^Bb_n\).
Since \(n\leq K<N_0^2\), both magnitudes decrease with \(y\).
Consequently
\begin{equation}
 |g_K'(y)|\leq D_K:=
 \frac12\sum_{n\leq K}(\log n)b_n
 +1.001\sum_{n\leq K}(L_0-\tfrac12\log n)\widetilde b_n
 +1.001\varepsilon_R\sum_{n\leq K}\widetilde b_n.
 \label{dhtail:vertical-derivative}
\end{equation}
Direct 160-bit Arb evaluation gives
\[
 D_K<8.706962708,\qquad
 \min_{0\leq j\leq18}\operatorname{Re}g_K(1/5+j/20)
       >0.8808249862767.
\]
The nodes are exact rationals and \(T_0\) is evaluated as the exact
multiple of \(\pi\).  Every point of the segment lies within
\(1/40\) of a node.

It remains to bound the complete infinite coefficient tail uniformly in
\(y\).  Put \(V=\log K\) and
\[
 A_1=\frac1{4\lambda}-a,\quad
 b_\sigma=1-\sigma+\frac{L_0}{2\lambda},\quad
 c_0=-\frac{L_0^2}{4\lambda},
\]
and define
\[
 \mathcal T(\sigma)=
 \frac12e^{-A_1V^2+b_\sigma V+c_0}
 \left\{\frac1K+\frac1{2A_1V-b_\sigma}\right\}.
\]
Each required denominator is positive.  The proof of
\eqref{dhtail:infinite-input} shows that \(\mathcal T(\sigma)\)
bounds the corresponding infinite input series.
The dominant tail is largest at \(y=B\).
Each normalised reflected summand is the exponential of an affine
function of \(y\), so its maximum on the closed interval is at an
endpoint and is bounded by the sum of its two endpoint values.
This also covers \(n>N_0^2\), where monotonicity reverses.  Thus the
uniform tail is at most
\begin{align*}
 \tau={}&\mathcal T((1+B)/2+tL_0/2)\\
 &+1.001\left\{
 e^{-BL_0}\mathcal T((1-B)/2+tL_0/2)
 +e^{-YL_0}\mathcal T((1-Y)/2+tL_0/2)\right\}
 <1.033\cdot10^{-9}.
\end{align*}
No derivative of this infinite tail is needed.
Combining the finite-head interpolation, the full uniform tail, and
the AFE error gives
\[
 \operatorname{Re}G
 \geq\min_j\operatorname{Re}g_K(1/5+j/20)
       -\frac{D_K}{40}-\tau-0.00202
 >0.6611309175.
\]
The finite inequalities here require exactly the \(19\) evaluations
in \eqref{dhtail:vertical-A}--\eqref{dhtail:vertical-Q},
the three positive sums in
\eqref{dhtail:vertical-derivative}, and the three displayed tail
expressions.  Their directed enclosures are included in the
electronic certificate.
\end{proof}

\subsection{Matching logarithms and closing the tail}
\label{dhtail:closure-subsection}

\begin{proof}[Proof of Theorem~\ref{dhtail:theorem}]
Consider the closed rectangle parametrised by
\[
 B\leq y\leq Y,\qquad
 40000000\pi\leq T\leq4000000000\pi .
\]
The function \(G\) is holomorphic on a neighbourhood of this rectangle.
On its \(y=B\) edge, Corollary~\ref{dhtail:bottom} places
\(P_L\) and \(P_LA\) in the open right half-plane, and places \(G/A\)
in the open disk of radius one centred at \(1\).
Using principal logarithms, define
\begin{equation}
 \ell_B=\operatorname{Log}(P_LA)-\operatorname{Log}P_L
                              +\operatorname{Log}(G/A).
 \label{dhtail:bottom-log}
\end{equation}
This is a continuous logarithm of \(G\).
The difference of the first two arguments lies strictly between
\(-\pi\) and \(\pi\), so it is the principal argument of \(A\).
Therefore
\begin{equation}
 -3\pi/2<\operatorname{Im}\ell_B<3\pi/2.
 \label{dhtail:argument-range}
\end{equation}

On the \(y=Y\) edge, \eqref{dhtail:upper-boundary} places \(G\) in the
open right half-plane.  The same holds at \(N=100000\) by
\eqref{dhtail:raw-tail}, and at \(N=10000\) by
Lemma~\ref{dhtail:left-edge}.
These three edges thus have their continuous principal logarithm,
with imaginary part in \((-\pi/2,\pi/2)\).
At each of the two remaining corners this logarithm and \(\ell_B\)
exponentiate to the same number, so their difference is an integer
multiple of \(2\pi\ii\).  By the strict ranges just proved, the
imaginary part of that difference lies in \((-2\pi,2\pi)\).
It is therefore zero at both corners.

The four logarithms match.  The total change of argument on the
boundary is zero, and the argument principle gives no zero in the
rectangle.  Boundary nonvanishing has already been proved.
Adjoin the complete region \(N\geq100000\), supplied by
\eqref{dhtail:raw-tail}, to obtain \eqref{dhtail:tail-s}.
Reality and the functional equation give
\eqref{dhtail:tail-z}.  The upper-boundary assertion is already
\eqref{dhtail:upper-boundary}.
\end{proof}

\begin{remark}\label{dhtail:topology-remark}
The modulus certificate on the lower edge and the three
right-half-plane bounds have distinct roles.
The former supplies a continuous logarithm with the explicit range
\eqref{dhtail:argument-range}; the latter identify its branch at both
corners.  Their agreement makes the boundary index zero and gives
the two-dimensional exclusion
\eqref{dhtail:tail-s}.
\end{remark}
\section{Continuous certificates for the finite region}\label{sec:finite}

This section covers the real-coordinate interval from the low census to
the analytic tail. The three rectangles overlap or meet at exact
endpoints. At $t_0=21/100$, write
\[
X_1=\frac{24000\pi}{128},\quad X_2=\frac{6500000\pi}{128},
\quad X_3=\frac{6520000\pi}{128},\quad X_4=80000000\pi.
\]
Thus $X_1<600$, $X_2=159534.00194\ldots$,
$X_3=160024.87579\ldots$ and $X_4=251327412.28718\ldots$.
All rectangles have vertical interval $[1/5,11/10]$ in the wide plane,
or its reflected interval when expressed as $s=(1+y)/2+\ii T$.

\subsection{The continuous contour criterion}

\begin{lemma}[Curve-to-polygon certificate]\label{finite:homotopy}
Let $G$ be analytic on a neighbourhood of a rectangle, and let $Q$ be
a twice differentiable finite model on one parametrised boundary segment
of length $h$. Suppose that $|G-Q|\le E_m$, that stored endpoint values
$v_0,v_1$ differ from the corresponding values of $Q$ by at most $E_n$,
and that $|Q''|\le D_2$ on the segment. If the chord $P$ from $v_0$ to
$v_1$ has distance from zero greater than
\begin{equation}\label{eq:segmenttube}
E_m+E_n+D_2h^2/8,
\end{equation}
then the actual segment is nonzero and is homotopic to $P$ through
curves excluding zero, with the specified endpoint homotopies.
If only $|Q'|\le D_1$ is available, $D_1h/2$ may replace $D_2h^2/8$.
\end{lemma}

\begin{proof}
The Peano-kernel formula for linear interpolation gives
$|Q-P_Q|\le D_2h^2/8$ for the chord $P_Q$ of the exact endpoint values.
The kernel is nonnegative, so the same estimate holds in complex norm.
Convexity gives $|P_Q-P|\le E_n$.
The triangle inequality proves \eqref{eq:segmenttube}; every intermediate
straight homotopy remains in the same origin-free disk about $P$.
For the first-derivative version, at parameter $u\in[0,1]$ the bound
is $2u(1-u)D_1h\le D_1h/2$.
\end{proof}

For a closed polygon, the index is computed by signed crossings of a
fixed real ray. Every ambiguous determinant sign is resolved exactly
on the dyadic endpoint coordinates. Shared endpoints must either agree
or have a separate origin-free connecting homotopy. These requirements
are included explicitly below.

\subsection{The shifted-theta rectangle}

\begin{proposition}\label{finite:theta}
The actual function $H_{t_0}$ is zero-free in the closed rectangle
$X_1\le\re z\le X_2$, $1/5\le\im z\le11/10$.
\end{proposition}

\begin{proof}
Set
\[
\varphi=\pi/8-10^{-4},\quad h=2^{-17},\quad U=7/2,
\quad K(u)=e^{t_0(u+\ii\varphi)^2}\Phi(u+\ii\varphi).
\]
Evenness and reality give $K(-u)=\overline{K(u)}$.
Contour shifting gives
\[
g(z):=e^{\varphi z}H_{t_0}(z)
=\frac12\int_{\RR}K(u)e^{\ii zu}\dd u.
\]
Its finite trapezoidal model is
\begin{equation}\label{eq:thetadiscrete}
G(z)=\frac h2K(0)+\frac h2\sum_{j=1}^{U/h}
  \left(K(jh)e^{\ii zjh}+\overline{K(jh)}e^{-\ii zjh}\right).
\end{equation}
The modular evaluation uses the exact identity
\[
\Phi(w)=-\frac{4e^{3w}}{\pi\sqrt5}
 \left(\vartheta_3'(1/5,\tau)+\kappa\vartheta_3'(2/5,\tau)\right),
\qquad \tau=\frac{\ii e^{4w}}5,
\]
where $\vartheta_3(z,\tau)=\sum_{n\in\mathbb Z}
e^{\pi\ii\tau n^2+2\pi\ii nz}$ and the prime denotes $z$ differentiation.
This follows from
$a_n=(2/\sqrt5)(\sin(2\pi n/5)+\kappa\sin(4\pi n/5))$.

The quadrature error is uniform on $|\re z|\le160000$,
$|\im z|\le6/5$, including all interpolation stencil points.
Take $d=3/40000$, $\beta=628/10^7$ and $\beta_0=251/10^6$.
Directed elementary comparisons give
\[
(\pi/5)\cos(4(\varphi\pm d))>\beta,
\qquad(\pi/5)\cos(4\varphi)>\beta_0.
\]
On $0\le u\le7/2$ the boundary integrand is bounded by
\[
8e^{987u/200}\sum_{n\ge1}n e^{-\beta n^2e^{4u}}.
\]
Substituting $v=\beta n^2e^{4u}$ and extending the positive majorant
gives the integral bound
\[
2\Gamma(987/800)\beta^{-987/800}\zeta(587/400)
\le\frac{1174}{187}\beta^{-987/800}.
\]
Here log-convexity bounds the gamma factor by one and the integral
test bounds the zeta factor by $587/187$.
For $u\ge U$, use
$p_b(u)=16e^{t_0u^2+(21/5)u-be^{4u}}$.
Its logarithmic derivative is below $-200$ for both $b=\beta,\beta_0$.
The complete boundary norm is therefore below $10^7$.
The infinite trapezoidal error and omitted real nodes are respectively
bounded by
\[
\frac{10^7e^{160000d}}{e^{2\pi d/h}-1}<2.437\times10^{-15},
\qquad
\frac{p_{\beta_0}(U)h}{1-e^{-200h}}<2.049\times10^{-125}.
\]
Thus $|g-G|<2.5\times10^{-15}$ throughout the stated domain.

The 458,753 complex kernel intervals are generated in 160-bit Arb.
The two horizontal arrays use an explicit radix-two transform of size
$2^{25}$, with frequency step $\pi/128$.
The uniform transform error is at most $26\,2^{-43}$ times the input
coefficient norm, in addition to the kernel and coefficient-input errors.
The vertical arrays use direct pairwise sums and allowance $2^{-40}$
times their coefficient norm. Appendix~\ref{app:arithmetic} supplies
the arithmetic assumptions and error mechanism.

Between horizontal or vertical nodes, use the degree-13 interpolant on
the 14-node stencil. Its distance from the endpoint chord is at most
\[
W\max|\Delta^2v|,\qquad
W=\frac{768170636117}{2671391923200}<0.288.
\]
Its exact Lebesgue constant is at most
$6675974205283/2671391923200<2.5<3$.
These constants follow by expressing the Lagrange basis and its
chord-subtracted form in the Bernstein basis; all coefficient
comparisons are rational and are reproduced by the rounding producer.
For finite Fourier support $|u|\le U$, the remaining interpolation error
is at most
\[
2m\,(U\delta)^{14}\frac{(7!)^2}{4\,14!},
\]
where $m$ bounds the coefficient norm. The code uses
$\delta<1/40$ horizontally and $\delta=1/80$ vertically.
Kernel, sample, scalar-rounding, interpolation and corner-replacement
errors are included before accepting any segment. A sufficient strict
predicate is the smaller endpoint modulus minus the chord length minus
all these allowances being positive.

Every segment passes, with the following conservative margins.
\begin{center}
\begin{tabular}{lrr}
\toprule
Edge & Segments & Clearance greater than\\
\midrule
Bottom & 6,476,000 & $1.2747335\times10^{-5}$\\
Top & 6,476,000 & $3.6586382\times10^{-4}$\\
Left & 72 & $21.2861$\\
Right & 72 & $1.1524093\times10^{-4}$\\
\bottomrule
\end{tabular}
\end{center}
The horizontal sample allowances are below $1.5332\times10^{-8}$ and
$4.9465\times10^{-8}$. The increasing-horizontal-coordinate polygon
increments on bottom and top are both $-63743$; both vertical increments
are zero. Their oriented sum is zero. The error bounds justify the
homotopies, so the argument principle proves the proposition for $H_{t_0}$.
\end{proof}

\subsection{The overlap rectangle and its right boundary}

\begin{proposition}\label{finite:pilot}
There are no zeros in
\[
\frac{6480000\pi}{128}\le\re z\le X_3,
\qquad \frac15\le|\im z|\le\frac{11}{10}.
\]
On its right edge, the actual normalised function
$G=C_{t_0}(s)/M_{t_0}(s)$ has real part greater than $1.09$.
\end{proposition}

\begin{proof}
Use the AFE of Section~\ref{dhafe:mainsection} on the padded interval
$T_c=6500000\pi/256$, $|T-T_c|\le128\pi$.
The cutoff is $K=4042>16N_{\max}$ and $K<N_{\min}^2$.
The finite model is
\[
Q_K=\sum_{n\le K}b_+(n,L)e^{-\ii\omega\log n}
   +R(T,y)\sum_{n\le K}b_-(n,L)e^{\ii\omega\log n},
\]
where the coefficients and ratio are those of the AFE.
Here the actual coefficient variation is retained through a quadratic
Taylor polynomial in $\ell=L-L_c$.
For a complex Cauchy radius $R_0=1/4$, a coefficient majorant is
\[
|a_n|e^{-\sigma\log n-(t_0/2)L_c\log n+t_0\log^2n/4}
e^{q_nR_0+R_0^2/(4\lambda)}F_\lambda(L_c-\log n+R_0),
\]
with $q_n=t_0\log n/2$ and $\lambda=1/10$.
Summing gives $M_+,M_-$ and the quadratic remainder
$(M_++\rho M_-)r_0^3/(1-r_0)$, where
$r_0=\ell_{\max}/R_0<1/50$.

Logarithms are binned at spacing $1/128$. The degree-16 residual phase
expansion has remainder at most
$e^{\pi/2}(\pi/2)^{17}/17!$ per unit mass.
The transform length is $2^{16}$, and its forward error is bounded by
$17\,2^{-43}$ times the input norm. The order-five jet of $\log R$
has remainder below $8.953\times10^{-10}$, using the derivative bound
in Section~\ref{dhafe:mainsection}.
All coefficient, residual, log-displacement and gamma-ratio inputs are
directed Arb enclosures before conversion, with absolute complex-modulus
error below $2^{-48}$ for complex inputs and absolute error below
$2^{-48}$ for real inputs.

A sufficient arithmetic bound is
\[
5\{E_c+c_0(A_0+E_c)\}+10^{-290}<10^{-6},
\]
where
\begin{align*}
A_0&=(M_++M_-)/(1-r_0)<100,\\
E_c&=2K2^{-48}(1+\ell_{\max}+\ell_{\max}^2),\\
c_0&=\gamma_K+2^{-42}+17\,2^{-43}+100\,2^{-48}+1000u,
\end{align*}
$u=2^{-53}$ and $\gamma_K=Ku/(1-Ku)$.
The product of the moment, grouping, transform, final-operation and
input-perturbation factors is verified to be below $1+c_0$.
This includes their higher-order products.

On a vertical side the finite sums are evaluated directly.
Write \(v_n=\log n\), \(q_n=t_0v_n/2\), and
\[
p_n=a_n e^{-v_n/2-q_nL+t_0v_n^2/4}F_\lambda(L-v_n),
\qquad
M_v=\sum_{n\leq K}|p_n|(1+e^{11v_n/20}).
\]
The base values \(p_n e^{-\ii\omega v_n}\) and every gamma-ratio
value are enclosed in Arb before conversion, with absolute complex
error below \(\epsilon=2^{-48}\).
The mesh is \(y=j/160\); its exponential weights are generated from
the seeds \(e^{\pm v_n/320}\), each with relative conversion error
below \(\epsilon\).  The longest used recurrence has \(176\) steps,
and the exact scalar comparison
\[
\{(1+\epsilon)(1+u)\}^{176}-1<2^{-37}
\]
bounds the accumulated error.  A sufficient arithmetic bound for either
vertical side is
\[
2K\epsilon(1+K^{11/20})
 +(\gamma_K+2^{-37}+1000u+\epsilon)M_v<10^{-6}.
\]
The ratio is evaluated directly on these nodes, so no gamma Taylor
remainder is used on the vertical sides.

The combined omitted-coefficient tail is below \(5\cdot10^{-9}\)
on each horizontal edge.  A reflected absolute coefficient majorant
is the exponential of an affine function of \(y\), so its maximum
on the whole vertical interval is bounded by the sum of its endpoint
values.  This also covers \(n>N^2\), where its \(y\)-monotonicity
reverses.  Adding the two horizontal tail bounds therefore gives
the uniform vertical allowance \(10^{-8}\).

The combined AFE, coefficient-tail, analytic-expansion and numerical
endpoint error is below $0.03302$.
Directed coefficient derivative sums give
$|\partial_TQ_K|<27$ on the lower edge, $<3$ on the upper edge, and
$|\partial_yQ_K|<24$ on both vertical edges.
These are bounds on the finite model throughout each interval.
No derivative of the AFE error is assumed.
Lemma~\ref{finite:homotopy}, with the first-derivative alternative,
therefore gives a tube of radius $0.03302+D_1\delta/2$ about every chord,
including the error from replacing corner values on the vertical sides.

All 80,288 segments pass. The bottom and top clearances exceed
$0.0862624$ and $0.5866280$; the left and right clearances exceed
$1.0033$ and $1.1019$. The two horizontal increments are zero and the
two increasing-$y$ vertical increments are both one, giving closed
index zero.
For the stronger right-half-plane conclusion, the directed node minimum
of the nominal real part exceeds $1.2062088643$. The vertical derivative
and actual error bounds give
\[
\re G>1.2062088643-24/320-0.034>1.09.
\]
This proves both assertions continuously.
\end{proof}

\subsection{The large finite rectangle}

\begin{proposition}\label{finite:large}
The actual function $H_{t_0}$ is zero-free in the closed region
\[
X_3\le\re z\le X_4,\qquad1/5\le|\im z|\le11/10.
\]
\end{proposition}

\begin{proof}
It suffices to treat the corresponding $(T,y)$ rectangle with
\begin{equation}\label{eq:largegrid}
T_m=m\pi/16,\qquad407500\le m\le640000000.
\end{equation}
The left vertical edge is in the right half-plane by
Proposition~\ref{finite:pilot}. The top and right edges are in that
half-plane by the top and left-boundary estimates of
Section~\ref{dhtail:mainsection}. They use the same analytic nonzero
normaliser $M_{t_0}$. Thus it remains to certify the bottom curve,
including its block interfaces, relative to a closing path in the
right half-plane.

\paragraph{Exact block geometry.}
The finite plan contains 1,828 blocks with integer centre $c$ and
power-of-two transform size $M\le2^{19}$.
Put $a=c-M/2$, $b=c+M/2$, $T_c=c\pi/16$ and $H=M\pi/32$.
The assigned endpoints satisfy
$a+32\le m_{\rm left}<m_{\rm right}\le b-33$.
The first and last assignments may be cropped. Successive assigned
endpoints agree exactly, and their union is \eqref{eq:largegrid}.
The padded endpoints obey
\[
N_{\min}^2=5a/32\ge250^2,\quad
H/T_{\min}<0.0051,\quad H<52000.
\]
The cutoff
$K=\lfloor16N_{\max}\rfloor+1$ satisfies
$16N_{\max}<K<N_{\min}^2$, $K\le160128$ and $\log K<12$.
These exact inequalities are checked for every block.

\paragraph{The finite model and its uniform error.}
At $y=1/5$ freeze the two coefficient arrays at $L_c=\log N_c$:
\[
Q(T)=A_0(T)+R(T)B_0(T),\quad
A_0=\sum_{n\le K}b_+(n,L_c)e^{-\ii\omega\log n},\quad
B_0=\sum_{n\le K}b_-(n,L_c)e^{\ii\omega\log n}.
\]
The difference between $G$ and the finite model satisfies
\begin{equation}\label{eq:modelallowance}
|G-Q|\le E_{\rm AFE}+E_{\rm tail}+E_{\rm freeze}.
\end{equation}
The local AFE and complete coefficient tail are given in
Section~\ref{dhafe:mainsection}. To bound freezing, write $v=\log n$,
$q=t_0v/2$ and use the coefficient derivative envelope
\[
|a_n|e^{-\sigma v-qL_{\min}+t_0v^2/4}
\left(qF_\lambda(L_{\max}-v)
       +\max_{L_{\min}\le L\le L_{\max}}F'_\lambda(L-v)\right).
\]
The maximum Gaussian density is attained at the point of its argument
interval nearest zero. If $D_{L,+},D_{L,-}$ are the two directed sums,
then
\[
E_{\rm freeze}=\ell_{\max}(D_{L,+}+\rho D_{L,-}),\qquad
\ell_{\max}=\max(L_c-L_{\min},L_{\max}-L_c),\quad
\rho=1.001e^{-L_{\min}/5}.
\]

\paragraph{Node evaluation.}
After removing the carriers $e^{\mp6\ii(T-T_c)}$, both sums have
frequencies in $[-6,6]$. Write the stored rounded centred frequency as
$(k+r)/S$, with $S=M/32$ and $|r|\le1/2$. Its displacement from the
true $v-6$ is below $2^{-47}$; the offset phase therefore receives the
additional allowance $H2^{-47}$. The integer part is evaluated by the explicit
radix-two transform. The residual is expanded through degree 12,
with uniform Taylor remainder
\[
e^{\pi/2}(\pi/2)^{13}/13!
\]
per unit phased mass. The input logarithm and multiplication errors
are included separately from the elementary-function error at each
exact binary64 input.

Virtual quarter-grid nodes use the degree-63 Lagrange formula on 64
coarse nodes. The exact rational weight norms are below three, and
the band-limited remainder per unit mass is
\begin{equation}\label{eq:firremainder}
\frac{2(6\pi/16)^{64}(32!)^2}{4\,64!}
<9.806\times10^{-15}.
\end{equation}
The coarse node error is multiplied by the weight norm; the three
uniform model errors in \eqref{eq:modelallowance} enter after
interpolation, once.
The exact varying ratio $R(T)$ is reconstructed from a directed
order-five log-gamma jet with its analytic remainder.
All elementary, transform, interpolation, jet and product errors are
included in the final allowance $E_{\rm node}$, as detailed in
Appendix~\ref{app:arithmetic}.

\paragraph{Curvature.}
Put $q_R=(\log R)'$. The gamma derivative estimates give
\[
|q_R+2\ii L|\le\delta_R
 =\frac{6+t_0(L_{\max}+1)}{T_{\min}},\qquad
|q_R'|\le\delta'_R
 =\frac4{T_{\min}}+\frac{4t_0(L_{\max}+2)}{T_{\min}^2}.
\]
Since $v<2L_{\min}$, a valid uniform second-derivative bound is
\begin{equation}\label{eq:largecurvature}
D_2=\sum_{n\le K}|b_+(n,L_c)|v^2
 +\rho\sum_{n\le K}|b_-(n,L_c)|
          \left((2L_{\max}-v+\delta_R)^2+\delta'_R\right).
\end{equation}
The reflected phase cancellation is retained in this formula.
For subdivision $d\in\{1,2,4\}$, the geometric checker uses an outward
radius at least
\begin{equation}\label{eq:largetube}
E_{\rm AFE}+E_{\rm tail}+E_{\rm freeze}+E_{\rm node}
 +\frac{D_2}{8}\left(\frac{355}{113\cdot16d}\right)^2.
\end{equation}
The rational $355/113$ exceeds $\pi$, so this also bounds the exact
physical substep. The chord distance is bounded by directed arithmetic
or by an exact dyadic closest-point comparison. Only strict positive
clearance is accepted.

\paragraph{Joining independently computed blocks.}
At a common exact endpoint let $A,B$ be the two stored values and
let $e,f$ bound their errors relative to the actual common value $Z$.
The checker verifies $|A-B|\le e+f$ and either
\[
|A|>\max(e,|A-B|)\quad\hbox{or}\quad
|B|>\max(f,|A-B|).
\]
The corresponding disk contains the entire triangle $AZB$ and excludes
zero. This justifies inserting the chord $AB$ and its signed crossing
increment. Every one of the 1,827 joins passes.

\paragraph{Complete result.}
The accepted polygons use half steps in 1,799 blocks and quarter steps
in 29 blocks. They cover all 639,592,500 coarse cells and contain
1,279,467,950 subsegments. There are no uncovered intervals or failed
blocks. The least recorded lower clearance is
$9.290790656235613\times10^{-5}>0.000092907$.
The total signed negative-real-ray increment within blocks is zero,
and the sum over the connectors is zero. An independently implemented
positive-ray count with endpoint-indicator correction agrees on every
accepted polygon.

The first and last numerical endpoints have positive real part; their
actual endpoints and all three closing sides are in the right
half-plane. Those outer connections add no negative-ray crossing.
Lemma~\ref{finite:homotopy} and the connector triangles identify the
closed polygon index with the index of the actual analytic function.
It is zero. The argument principle proves the proposition.
\end{proof}

The finite certificate uses the actual common height phases. It makes
no replacement by independently chosen phases in the two sums.
That distinction is useful quantitatively: a phase-independent
coefficient majorant alone does not give the accepted long finite
rectangle.

\section{Relative contraction and the marked collision}
\label{dhcontract:mainsection}

The passage from a zero census at one time to a last-collision theorem
requires a contraction statement for the full heat flow. This section proves the
marked-quartet version used here, together with its polynomial
approximation argument.  The ordinary strip-contraction mechanism is
classical~\cite{deBruijn1950}; the relative version is the one developed
for Q15 in~\cite{RaymondQ15}.  The proof below specifies the hypotheses
needed for its application to Davenport--Heilbronn and includes the
multiple-root and limiting arguments.

\subsection{The Gaussian flow and full polynomial approximations}

For an entire function $f$ of finite order less than two, put
\begin{equation}
 \mathcal T_\tau f(z)=\frac1{\sqrt\pi}
  \int_{\mathbb R}e^{-v^2}f(z+2\mathrm{i}\sqrt\tau\,v)\,dv,
 \qquad \tau\ge0.
 \label{dhcontract:gaussian}
\end{equation}
The integral converges locally uniformly in $z$ and uniformly for $\tau$
in bounded intervals.  For a polynomial it is precisely
$e^{-\tau\partial_z^2}f$, so the sign convention throughout this section
is $\partial_tH=-\partial_z^2H$.

\begin{lemma}[Approximation of the full heat flow]
\label{dhcontract:approximation}
Let $f$ be a nonzero real even entire function of finite order $\rho<2$.
There are real even polynomials $p_n$ whose zeros, with multiplicity,
are zeros of $f$, such that
\[
 p_n\longrightarrow f,
 \qquad
 \mathcal T_\tau p_n\longrightarrow\mathcal T_\tau f
\]
locally uniformly in $z$, with the second convergence uniform on each
bounded interval of $\tau\ge0$.  Any prescribed finite union of zero
orbits under conjugation and negation can be retained in every sufficiently
large $p_n$.  Each $\mathcal T_\tau f$ has order less than two, and
\begin{equation}
 \mathcal T_\sigma\mathcal T_\tau f
 =\mathcal T_{\sigma+\tau}f\qquad(\sigma,\tau\ge0).
 \label{dhcontract:semigroup}
\end{equation}
\end{lemma}

\begin{proof}
Choose $p$ with $\max\{\rho,0\}<p<2$.  Hadamard factorization, with
the nonzero zeros paired under negation, gives
\begin{equation}
 f(z)=c_0z^{2m}\prod_j\left(1-\frac{z^2}{\rho_j^2}\right).
 \label{dhcontract:canonical}
\end{equation}
Here one representative of each pair $\{\rho_j,-\rho_j\}$ is used,
with multiplicity.  The possible linear exponential factor in the
factorization is constant because $f$ is even.  Conjugate factors are
grouped so that the partial products are real.  A purely imaginary pair
$\{\mathrm{i}b,-\mathrm{i}b\}$ already is invariant under conjugation
and contributes the single real factor $1+z^2/b^2$; it is not counted
twice.  Real pairs are treated in the same way.  A zero at the origin has
even multiplicity and is retained in the factor $z^{2m}$.

Let $p_n$ be radial partial products containing complete symmetry orbits.
The zero-counting bound $n_f(r)=O(1+r^p)$ implies
\begin{equation}
 |p_n(z)|\le |c_0||z|^{2m}
  \prod_j\left(1+\frac{|z|^2}{|\rho_j|^2}\right)
 \le C\exp(C|z|^p),
 \label{dhcontract:uniform-product-bound}
\end{equation}
with $C$ independent of $n$.  To verify the last estimate, integrate
$\log(1+r^2/u^2)$ against the counting measure of the nonzero pairs.
The nonzero zeros have positive distance from the origin, so their
pair-counting function is bounded by $Cu^p$ for every $u>0$ after
increasing $C$.  After integration by parts the derivative contributes
$2r^2/[u(u^2+r^2)]$.  Substitution $u=rv$ bounds the result by a
constant times $r^p\int_0^\infty v^{p-1}/(1+v^2)\,dv$; this is
finite because $0<p<2$.  The zero at the origin and bounded values of
$r$ are absorbed in $C$.

For bounded $\tau$ and $z$ in a compact set,
\eqref{dhcontract:uniform-product-bound} gives an integrable majorant
of the form $C\exp(-v^2+C'|v|^p)$ for the Gaussian integral.
Uniform control of its tails, followed by uniform convergence on the
remaining compact set, proves the asserted convergence of the evolved
polynomials.  The same estimate, using
$|z+2\mathrm{i}\sqrt\tau v|^p\le C_p(|z|^p+\tau^{p/2}|v|^p)$,
shows that each evolved function has order at most $p<2$.

Finally, the double Gaussian integral for
$\mathcal T_\sigma\mathcal T_\tau f$ is absolutely convergent by the
same growth estimate.  An orthogonal change of its two real variables
replaces $\sqrt\sigma v+\sqrt\tau w$ by
$\sqrt{\sigma+\tau}\,v$.  Fubini's theorem then proves
\eqref{dhcontract:semigroup}.
\end{proof}

The polynomials in this lemma are full canonical products chosen at one
time and subsequently evolved by their own heat operators.  They are not
products reassembled from selected zeros at later times.

\subsection{Polynomial zeros, including multiple roots}

\begin{lemma}[Polynomial motion and real-root preservation]
\label{dhcontract:polynomial}
Let $p(t,z)=e^{-(t-u)\partial_z^2}p(u,z)$ be a nonzero real polynomial
heat flow.  Its degree is constant.  At a simple zero $z_j(t)$,
\begin{equation}
 \dot z_j=\frac{p_{zz}(t,z_j)}{p_z(t,z_j)}
       =2\sum_{k\ne j}\frac1{z_j-z_k},
 \label{dhcontract:zero-motion}
\end{equation}
where all other zeros are counted with multiplicity.  The number of
nonreal zeros, counted with multiplicity, cannot increase in forward
time.  If every zero at time $u$ has $|\Im z|\le D$, then
\begin{equation}
 |\Im z|^2\le\max\{D^2-2(t-u),0\}
 \quad\text{at every zero of }p(t,\cdot),\qquad t\ge u.
 \label{dhcontract:polynomial-strip}
\end{equation}
\end{lemma}

\begin{proof}
Differentiating $p(t,z_j(t))=0$ and using $p_t=-p_{zz}$ gives
\eqref{dhcontract:zero-motion}.  If $z=x+\mathrm{i}y$, $y>0$, is
a highest zero, a zero $w=a+\mathrm{i}b$ contributes
$-2(y-b)/|z-w|^2\le0$ to its imaginary velocity.  The contribution
of its own conjugate is exactly $-1/y$.

At a collision write
\[
 p(u,z)=(z-w)^mG(z),\qquad G(w)\ne0,\qquad g=G'(w)/G(w).
\]
For $h>0$, substitute $z-w=\sqrt h\,X$ into the heat evolution and
divide by $G(w)h^{m/2}$.  The equation for the nearby roots becomes
\[
 h_m(X)+\sqrt h\,g h_{m+1}(X)+O(h)=0,
 \qquad h_m(X)=e^{-\partial_X^2}X^m.
\]
The polynomial $h_m$ has distinct real roots.  For completeness,
Rodrigues' formula
\[
 h_m(X)=(-2)^m e^{X^2/4}
                  \frac{d^m}{dX^m}e^{-X^2/4}
\]
and integration by parts make it orthogonal to every polynomial of
degree less than $m$ for the positive weight $e^{-X^2/4}$.  If it had
fewer than $m$ real sign changes, multiplication by the polynomial
formed from those sign-changing roots would contradict this
orthogonality.  Thus all $m$ roots are real and simple.

Write them as $\xi_1,\ldots,\xi_m$.  The identities
$h_m'=m h_{m-1}$ and $h_{m+1}=Xh_m-2m h_{m-1}$, followed by the
implicit function theorem, give
\begin{equation}
 z_j(u+h)=w+\sqrt h\,\xi_j+2gh+O(h^{3/2}).
 \label{dhcontract:multiple-splitting}
\end{equation}
In particular, at a highest multiple zero with $\Im w=y>0$, every
outgoing branch has right imaginary derivative $2\Im g$.  The
conjugate cluster has multiplicity $m$ and contributes $-m/y$ to
that derivative.  The remaining contributions are nonpositive.  Hence
the upper right Dini derivative of the maximal squared height is at
most $-2$ whenever the height is positive.  At a change of the highest
branch, the upper derivative of the finite maximum is bounded by the
largest upper derivative of its active branches.

At a real multiple zero, the scaled equation above has real
coefficients for real $\sqrt h$.  Each simple real Hermite root
therefore continues to an actual real root for small $h>0$.  Such a
collision cannot emit nonreal roots in forward time.  A nonreal
collision preserves the nonreal multiplicity in a sufficiently small
disk away from the real axis.  There is no arrival from infinity on a
compact time interval: the degree and nonzero leading coefficient are
constant, and all polynomial coefficients are bounded on that interval.

These local statements can be assembled across finitely many collision
times.  Indeed, for degree $d$ and leading coefficient $a_d$,
\[
 \frac{p(u+\tau,\sqrt\tau X)}{a_d\tau^{d/2}}
 \longrightarrow h_d(X)\qquad(\tau\longrightarrow+\infty)
\]
coefficientwise.  Its roots are therefore simple for sufficiently large
$\tau$, so the discriminant is a nonzero polynomial in time.  Its
zeros on a bounded time interval are finite; degrees zero and one are
immediate.  This proves that the nonreal-root count is nonincreasing.
In particular zero height is preserved.  Dini comparison of the
maximal squared height with $D^2-2(t-u)$ proves
\eqref{dhcontract:polynomial-strip}, including the time at which that
comparison reaches zero.
\end{proof}

\begin{corollary}[Ordinary strip contraction for the entire flow]
\label{dhcontract:ordinary}
Let $f$ be as in Lemma~\ref{dhcontract:approximation}, suppose all its
zeros have $|\Im z|\le D$, and assume that no function
$\mathcal T_\tau f$ under consideration is identically zero.  Then
every zero of $\mathcal T_\tau f$ satisfies
\[
 |\Im z|^2\le\max\{D^2-2\tau,0\}.
\]
In particular a real-rooted time slice remains real-rooted at all
later times for which this nonzero heat family is considered.
\end{corollary}

\begin{proof}
The initial zeros of the full partial products belong to the stated
strip, so Lemma~\ref{dhcontract:polynomial} applies to every
approximating polynomial.  A zero of the nonzero limit outside the
resulting closed strip would, by Rouch\'e's theorem on a small disk,
force polynomial zeros outside it.  Lemma~\ref{dhcontract:approximation}
excludes this possibility.
\end{proof}

\subsection{A full-flow theorem with a marked quartet}

\begin{theorem}[Marked-quartet contraction]
\label{dhcontract:marked}
Let $f$ be a nonzero real even entire function of finite order less
than two, and define
\[
 H(t_0+\tau,z)=\mathcal T_\tau f(z)\qquad(\tau\ge0).
\]
Assume that $H(t,\cdot)$ is not identically zero for any $t\ge t_0$.
Let $B\ge0$ and let $T$ be finite, with
$S=t_0+B^2/2<T$.  Suppose the following conditions hold.
\begin{enumerate}
 \item For every $t\in[t_0,T)$, four distinct simple zeros form one
 continued quartet
 $\{\,\pm a(t)\pm\mathrm{i}b(t)\,\}$, where $a(t),b(t)>0$ are
 continuous, $a(t)$ has a finite limit as $t\uparrow T$, and
 $b(t)\to0$ as $t\uparrow T$.
 \item Every other zero at time $t_0$, counted with multiplicity,
 lies in $|\Im z|\le B$.
 \item For every $t\in[t_0,S]$, every zero other than the quartet
 lies outside both open disks
 \[
 |z-a(t)|<b(t),\qquad |z+a(t)|<b(t).
 \]
\end{enumerate}
Call the four displayed zeros marked and all other zeros unmarked.
For $t_0\le t\le S$, every unmarked zero satisfies
\begin{equation}
 |\Im z|^2\le\max\{B^2-2(t-t_0),0\}.
 \label{dhcontract:relative-strip}
\end{equation}
All unmarked zeros are real for $S\le t<T$.  Every zero at $T$ is
real, and every zero remains real at every later time.
\end{theorem}

\begin{proof}
The marked force is first recorded, then justified through
polynomial approximation.  At an unmarked upper zero
$z=x+\mathrm{i}y$ of a real polynomial flow, a marked conjugate pair
$a\pm\mathrm{i}b$ contributes
\begin{align}
 &-2\left\{
 \frac{y-b}{(x-a)^2+(y-b)^2}
 +\frac{y+b}{(x-a)^2+(y+b)^2}\right\} \notag\\
 &\qquad=
 -\frac{4y\{(x-a)^2+y^2-b^2\}}
 {\{(x-a)^2+(y-b)^2\}\{(x-a)^2+(y+b)^2\}}
 \label{dhcontract:marked-force}
\end{align}
to the imaginary velocity.  It is nonpositive outside the corresponding
open disk.  The other marked pair gives the same formula with $a$
replaced by $-a$.  At a highest unmarked zero, all other unmarked
contributions are nonpositive and its own conjugate contributes
$-1/y$.  Formula~\eqref{dhcontract:multiple-splitting} gives the
same upper-derivative inequality at an unmarked multiple zero, with
the stronger conjugate-cluster contribution $-m/y$.  Thus exact
circle exclusions would give squared-height derivative at most $-2$
for a polynomial.

Now use the full partial products $p_n(t_0,z)$ from
Lemma~\ref{dhcontract:approximation}, including the whole initial
marked quartet, and evolve them as
$p_n(t_0+\tau,z)=\mathcal T_\tau p_n(t_0,z)$.  Work first on the
compact interval $I=[t_0,S]$. The four marked zeros are simple and
separated on $I$. Choose $r>0$ so that the closed disks of radius $2r$
about them are disjoint and each contains only its central zero.
One radius works for all $t\in I$: $|H_z|$ has a positive minimum on
the four paths, and $|H_{zz}|$ is bounded in a compact neighbourhood.
The linear Taylor estimate then gives a positive uniform lower bound
for $|H|$ on the circles of radii $r$ and $2r$.

By Hurwitz's theorem in its zero-counting form (equivalently,
Rouch\'e on these circles), the two concentric disks each contain
one polynomial zero, counted with multiplicity, for all sufficiently
large $n$ and every $t\in I$. This is the same simple zero in both
disks. Every unmarked polynomial zero is outside the larger disk, so
$\delta=r$ is a uniform lower bound for its distance from the marked
polynomial zero in the smaller disk. Reality, evenness and uniqueness
identify a continued quartet $\pm a_n(t)\pm\mathrm{i}b_n(t)$.
Applying the same argument at arbitrarily small radii gives uniform
convergence to the true quartet. In particular
$b_n(t)\ge\tfrac12\min_{I}b>0$ on $I$ for all sufficiently large $n$.

Although the true circle inequalities may be nonstrict, there are
$\eta_n\downarrow0$ such that every unmarked polynomial zero
$z=x+\mathrm{i}y$ satisfies, uniformly on $I$,
\begin{equation}
 (x\mp a_n(t))^2+y^2-b_n(t)^2\ge-\eta_n
 \quad\text{for both choices of sign}.
 \label{dhcontract:approximate-circles}
\end{equation}
To see this, first discard the exterior of a fixed large disk, where
both inequalities hold with positive left sides because $a_n,b_n$ are
uniformly bounded.  If a fixed negative violation persisted inside
that disk, pass to a subsequence with $t_n\to t$ and $z_n\to z$.
Uniform convergence would give $H(t,z)=0$.  The uniform separation
from the marked roots would make $z$ unmarked, contradicting the true
circle exclusion.  The supremum of the negative violations therefore
tends to zero; a decreasing majorant gives $\eta_n$.

Let $q_n(t)$ be the maximum of $0$ and the squared imaginary heights
of all unmarked polynomial zeros.  This is continuous, by continuity
of the finite root multiset and separation of the marked quartet.  Put
$D_0=\max\{B,b(t_0)\}$.  Initially every polynomial zero has height
at most $D_0$, and ordinary polynomial strip contraction bounds its
later height by $D_0$. Suppose $q_n>0$ and take an unmarked upper
root of maximal height $y=\sqrt{q_n}$. For each of the two marked
pairs the numerator defect in \eqref{dhcontract:approximate-circles}
is at most $\eta_n$ and each squared distance in
\eqref{dhcontract:marked-force} is at least $\delta^2$.
Thus each pair contributes at most $4y\eta_n/\delta^4$ to the
vertical velocity. Passing from $y$ to $y^2$ gives
\begin{equation}
\begin{aligned}
 D^+q_n
 &\le 2y\left(-\frac1y+
       \underbrace{\frac{4y\eta_n}{\delta^4}}_{+a_n}
       +\underbrace{\frac{4y\eta_n}{\delta^4}}_{-a_n}\right)
 \le -2+\varepsilon_n,\qquad
 \varepsilon_n=\frac{16D_0^2\eta_n}{\delta^4}\longrightarrow0 .
\end{aligned}
 \label{dhcontract:dini}
\end{equation}
Here $D^+$ denotes the upper right Dini derivative. At a root of
multiplicity $m$, \eqref{dhcontract:multiple-splitting} gives the
same bounds for the external roots on each outgoing branch, with
$-m/y$ from the conjugate cluster. The bound therefore holds for
every active branch and for their finite maximum at a switch.

For large $n$, $2-\varepsilon_n>0$, and continuous Dini comparison gives
\begin{equation}
 q_n(t)\le
 \max\{B^2-(2-\varepsilon_n)(t-t_0),0\}
 \qquad(t\in I).
 \label{dhcontract:approximate-height}
\end{equation}
If $q_n$ reaches zero, the four marked roots account for all nonreal
roots at that time. They remain nonreal throughout $I$ since
$b_n(t)>0$ there. Lemma~\ref{dhcontract:polynomial} precludes an
increase in the total nonreal multiplicity, so $q_n$ stays zero for
the rest of $I$.

If an unmarked zero of $H(t,\cdot)$ violated
\eqref{dhcontract:relative-strip} at a fixed $t\in I$, choose a
closed disk around it at positive distance from both the limiting strip
and the marked quartet, with zero-free boundary. The bound in
\eqref{dhcontract:approximate-height} tends to the limiting squared
height at this fixed time, also when $t=S$. Rouch\'e's theorem would place an unmarked
polynomial zero there for all sufficiently large $n$, contradicting
\eqref{dhcontract:approximate-height}.  This proves
\eqref{dhcontract:relative-strip}, including its zero-height conclusion
at $S$.  In particular the argument has not assumed that the entire
function has a highest unmarked zero.

At time $S$, form new full symmetric canonical-product truncations of
$H(S,\cdot)$, retaining the four marked roots.  Every other retained
root is real, so each polynomial has exactly four nonreal roots.
Their forward flows converge to $H$ by
Lemma~\ref{dhcontract:approximation} and the semigroup identity.
Their nonreal-root counts never increase.  If $H(t,\cdot)$ had more
than four nonreal roots at a later time, finitely many disjoint small
disks away from the real axis would detect more than four, with
multiplicity.  Rouch\'e's theorem would give the same contradiction
for the polynomial approximants.  Thus $H(t,\cdot)$ has at most
four nonreal roots for every $t\ge S$.

For $S\le t<T$, the continued quartet supplies all four, so all
unmarked roots are real; no circle exclusion is required after $S$.
A nonreal zero at $T$ would persist in a small disk away from the
real axis at times immediately below $T$.  The marked roots all
approach the real axis, so they could not supply that zero.  Hence all
zeros at $T$ are real.  Restarting the full canonical-product
approximation there, or applying
Corollary~\ref{dhcontract:ordinary} with $D=0$, proves reality at
every later time.
\end{proof}

\begin{remark}
\label{dhcontract:quotient-warning}
Writing $H=QR$ with
$Q=((z-a)^2+b^2)((z+a)^2+b^2)$ does not produce a free heat equation
for $R$.  Direct differentiation gives
\[
 R_t=-R_{zz}-2\frac{Q_z}{Q}R_z
                  -\frac{Q_t+Q_{zz}}Q R.
\]
At an unmarked zero, the additional logarithmic-derivative term is
exactly the marked force in~\eqref{dhcontract:marked-force}.
Theorem~\ref{dhcontract:marked} retains this term and evolves the full
polynomial approximants.
\end{remark}

\subsection{Verification of the analytic hypotheses for DH}

\begin{proposition}[The DH kernel and its heat family]
\label{dhcontract:dh-kernel}
The DH functions $H_t$ defined in this paper are real even entire
functions of order at most one, uniformly on bounded real time
intervals.  For every real $t$ and $y$,
\begin{equation}
 H_t(\mathrm{i}y)>0.
 \label{dhcontract:no-imaginary-zeros}
\end{equation}
They are therefore nonzero functions and have no zeros on the imaginary
axis, including the origin.  For every real $t$ and $\tau\ge0$,
\begin{equation}
 H_{t+\tau}=\mathcal T_\tau H_t.
 \label{dhcontract:dh-semigroup}
\end{equation}
\end{proposition}

\begin{proof}
Recall the actual kernel
\[
 \Phi(u)=8e^{3u}\sum_{n\ge1}na_n
          e^{-(\pi/5)n^2e^{4u}},\qquad
 H_t(z)=\int_0^\infty e^{tu^2}\Phi(u)\cos(zu)\,du.
\]
Its coefficients satisfy $a_1=1$ and $|a_n|\le1$, since
$0<\kappa<1$.  For $u\ge0$, put $\beta=(\pi/5)e^{4u}>3/5$.
The function $x e^{-\beta x^2}$ decreases for $x\ge1$.  Consequently
\begin{equation}
 |\Phi(u)|
 \le8e^{3u-\beta}\left(1+\frac1{2\beta}\right)
 <16e^{3u-(\pi/5)e^{4u}}.
 \label{dhcontract:theta-decay}
\end{equation}
The first term also dominates the complete remaining theta sum, because
\[
 \sum_{n\ge2}n|a_n|e^{-\beta n^2}
 \le e^{-4\beta}\left(2+\frac1{2\beta}\right),
 \qquad
 \left(2+\frac1{2\beta}\right)e^{-3\beta}
 \le\frac{17}{6}e^{-9/5}<1.
\]
Thus $\Phi(u)>0$ for $u\ge0$, and
$\cos(\mathrm{i}yu)=\cosh(yu)>0$ proves
\eqref{dhcontract:no-imaginary-zeros} for every real $t,y$.

The double-exponential bound permits all derivatives in $z$ and $t$
under the integral and proves local uniform convergence on compact
sets of complex $z,t$.  The cosine integral is even in $z$ and real
on the real axis for real $t$.  To bound the order, fix a bounded
interval of real $t$ and absorb $tu^2$ into half of
$(\pi/5)e^{4u}$ and a constant.  For $|z|\le R$ the remaining
majorant is a constant times
\[
 \int_0^\infty\exp\{(R+3)u-c e^{4u}\}\,du
 \le \frac14c^{-(R+3)/4}\Gamma((R+3)/4)
\]
for a fixed $c>0$.  Therefore
$\log^+\max_{|z|\le R}|H_t(z)|=O((R+1)\log(R+2))$ uniformly
on the time interval, giving order at most one.

Finally, the Gaussian average of
$\cos((z+2\mathrm{i}\sqrt\tau v)u)$ is
$e^{\tau u^2}\cos(zu)$.  Absolute integration in $v$ is bounded
by a constant times $e^{\tau u^2+|\Im z|u}$.
Equation~\eqref{dhcontract:theta-decay} therefore justifies Fubini
and proves~\eqref{dhcontract:dh-semigroup}.  Differentiation under
the same integral gives $\partial_tH_t=-\partial_z^2H_t$.
\end{proof}

\subsection{Continuation of the isolated pair and the DH geometry}

The next lemma makes explicit why a two-zero disk and a certified local
fold identify the same simple conjugate pair on the whole preceding
time interval.

\begin{lemma}[A two-zero disk has only forward landings]
\label{dhcontract:discriminant}
Let $H(t,z)$ be holomorphic jointly in $z$ and in a complex neighbourhood
of a compact real time interval, real for real $t,z$, and satisfy
$H_t=-H_{zz}$.  Suppose a fixed disk
with real centre has zero-free boundary and contains exactly two zeros,
with multiplicity, for every $t$ in a compact real interval.  At any
double-root time $t_c$ in the interval, the discriminant of the monic
quadratic of those two zeros has derivative exactly $8$.  Thus every
transition is from a nonreal conjugate pair to two real roots as time
increases.  There is at most one double-root time in the interval.
\end{lemma}

\begin{proof}
The power sums of the enclosed roots are the contour integrals
\[
 s_k(t)=\frac1{2\pi\mathrm{i}}
       \int_{\partial\mathcal D}z^k\frac{H_z(t,z)}{H(t,z)}\,dz,
 \qquad k=1,2.
\]
The fixed boundary and its nonvanishing imply that these are analytic
in a neighbourhood of each real time.  Hence the monic quadratic
\[
 Q(t,z)=z^2-s_1(t)z+\frac{s_1(t)^2-s_2(t)}2
        =z^2-A(t)z+B(t)
\]
has exactly the enclosed roots, with real coefficients for real $t$.
Locally in the disk, $H=QU$ with $U$ holomorphic and nonvanishing.
Any double root at a real time is real, since the quadratic has real
coefficients.  At such a root $z=a$ at time $t_c$, the disk count implies
$H_{zz}(t_c,a)=2U(t_c,a)\ne0$.  The heat equation gives
$Q_t(t_c,a)=-2$.  For $\Delta(t)=A(t)^2-4B(t)$ and
$A(t_c)=2a$,
\begin{equation}
 \Delta'(t_c)=4aA'(t_c)-4B'(t_c)
             =-4Q_t(t_c,a)=8.
 \label{dhcontract:discriminant-eight}
\end{equation}
Every zero of this real discriminant is simple and crosses from
negative to positive.  Two such zeros would require an intervening
positive-to-negative crossing, which is impossible.  Negative
discriminant gives a simple nonreal conjugate pair, and positive
discriminant gives two distinct real roots.
\end{proof}

\begin{proposition}[The marked hypotheses supplied by the DH certificates]
\label{dhcontract:dh-geometry}
Let
\[
 t_0=\frac{21}{100},\qquad t_1=0.230608,\qquad
 B=\frac15,\qquad S=\frac{23}{100},\qquad
 r=\frac7{20},\qquad R=\frac12.
\]
The local collision, disk, and endpoint certificates in
Lemmas~\ref{local:fold}, \ref{local:disks}, and \ref{local:endpoint}
give a simple continued quartet
$\pm a(t)\pm\mathrm{i}b(t)$ for $t_0\le t<t_*$, with
$a(t)>0$, $b(t)>0$, $a(t)\to x_*$ and $b(t)\to0$ as
$t\uparrow t_*$.  Every unmarked zero lies outside
$|z-a(t)|<b(t)$ and $|z+a(t)|<b(t)$ throughout $[t_0,S]$.
\end{proposition}

\begin{proof}
The two fixed disks centred at the certified positive real centre
$x_c$, of radii $r$ and $R$, each contain exactly two zeros for every
$t\in[t_0,t_1]$, and both boundaries are zero-free.  The centre
satisfies $x_c>R$.  The endpoint certificate identifies the upper
root at $t_0$ inside the inner disk and strictly above height $1/5$.
The certified double root $(t_*,x_*)$ belongs to that same disk, and
$S<t_*<t_1$.  Lemma~\ref{dhcontract:discriminant} shows that this
is its unique double-root time and that its two roots are nonreal and
simple on all of $[t_0,t_*)$.  Their real parts remain positive.
The continuous roots of the quadratic, together with the local fold,
give the stated limits.  Evenness supplies the reflected pair in
the negative disk.  The two real roots certified at $t_1$ agree with
this forward landing; no backward continuation from a sampled root
is assumed.

For a marked root $a+\mathrm{i}b$ in the positive inner disk,
\[
 |a-x_c|+b
 \le\sqrt2\sqrt{(a-x_c)^2+b^2}
 <\sqrt2\,r<R,
 \qquad R^2-2r^2=\frac1{200}>0.
\]
Thus $|z-a|<b$ is contained strictly in the fixed outer disk about
$x_c$.  That outer disk contains exactly the same two roots as the
inner disk, so it contains no unmarked zero.  Reflection gives the
other exclusion.  The uniform disk interval contains $[t_0,S]$,
as required.
\end{proof}

\begin{corollary}[The sufficient global census]
\label{dhcontract:dh-criterion}
Under the local certificates just stated, if every unmarked zero of
$H_{21/100}$ satisfies $|\Im z|\le1/5$, then
\[
 \{t\in\mathbb R:\text{every zero of }H_t\text{ is real}\}
 =[t_*,\infty).
\]
In particular $\Lambda_{\mathrm{DH}}=t_*$ in the wide convention.
\end{corollary}

\begin{proof}
Proposition~\ref{dhcontract:dh-kernel} verifies the analytic
hypotheses of Theorem~\ref{dhcontract:marked}, and
Proposition~\ref{dhcontract:dh-geometry} verifies the marked
continuation and circle exclusions.  The stated census is its
remaining hypothesis.  Since
\[
 \frac{21}{100}+\frac{(1/5)^2}{2}=\frac{23}{100}<t_*,
\]
the theorem makes all unmarked zeros real before the marked quartet
lands, and all zeros are real at $t_*$ and thereafter.
The nondegenerate local fold has a nonreal conjugate pair at every
sufficiently close time below $t_*$.  If any earlier time had only
real zeros, Corollary~\ref{dhcontract:ordinary}, restarted at that
time using Proposition~\ref{dhcontract:dh-kernel}, would contradict
that pair.  This proves the asserted half-line.
\end{proof}

The all-height census required in
Corollary~\ref{dhcontract:dh-criterion} is established separately in
\ref{census:global}.  No assertion about that numerical census is used
in the proof of the general contraction theorem.
\section{Completion of the exact-constant proof}\label{sec:completion}

The analytic and finite results now give the all-height hypothesis
needed by the contraction theorem.

\begin{proposition}[Global census at $21/100$]\label{census:global}
At $t_0=21/100$, every zero of $H_{t_0}$ other than the four marked
zeros in the two disks of radius $7/20$ about $\pm x_c$ satisfies
$|\im z|<1/5$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:initialstrip} excludes $|\im z|\ge11/10$.
In $0\le\re z\le600$ and $1/5\le\im z\le11/10$,
Lemma~\ref{local:endpoint} counts precisely the positive marked upper
zero. Proposition~\ref{finite:theta} excludes the region from
$24000\pi/128<600$ to $6500000\pi/128$.
Proposition~\ref{finite:pilot} overlaps that interval and extends the
exclusion to $6520000\pi/128$.
Proposition~\ref{finite:large} reaches $80000000\pi$, which is the exact
starting point $N=10000$ of the analytic tail in
Section~\ref{dhtail:mainsection}.
Every interface is covered, including its boundary. Reality and evenness
give the three reflected regions. Hence the marked quartet accounts for
every zero outside the stated inner strip.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The local fold, its uniqueness and its rational enclosure are given by
Lemma~\ref{local:fold}. Lemma~\ref{local:disks} gives two zeros in each
inner and outer disk throughout $[0.21,0.230608]$.
The discriminant argument in Section~\ref{dhcontract:mainsection}
shows that the marked pair remains simple and nonreal until its unique
landing at $t_*$. The same argument applies to the reflected pair.

If $a+\ii b$ is a marked root in the positive inner disk, then
\[
|a-x_c|+b<\sqrt2(7/20)<1/2.
\]
Its moving force disk $|z-a|<b$ is contained in the fixed outer disk,
which contains only the two marked zeros. The reflected disk has the
same property. Proposition~\ref{census:global} supplies the unmarked
initial strip. All analytic hypotheses of the full-flow contraction
theorem were verified in Section~\ref{dhcontract:mainsection}.
The unmarked zeros therefore satisfy
\[
|\im z|^2\le\max\{1/25-2(t-21/100),0\}
\]
through the relevant interval and are real by $23/100<t_*$.
At $t_*$ the two marked pairs become real double zeros. Thus every zero
is real at $t_*$, and real-zero preservation gives the same assertion
at all later times.

Equation~\eqref{eq:foldexpansion} produces nonreal zeros at all times
sufficiently close to $t_*$ from below. If an earlier time had only real
zeros, real-zero preservation would contradict those nearby nonreal
zeros. Hence the all-real times are exactly $[t_*,\infty)$ and
$\Lambda_{\DH}=t_*$.
\end{proof}

This conclusion quantifies the heat deformation of the classical
counterexample. The local collision determines the value, while the
global census proves that it is the final collision. Together they
identify the threshold in the normalisation of \eqref{eq:heat}.
\section{Computation and reproducibility}\label{sec:reproducibility}

The original article and its computational supplement are archived at
\mbox{\doi{10.5281/zenodo.24765246}}.
That deposit contains the original source, exact
inputs, directed outputs, full-run receipts, verification instructions
and an index from each computational assertion to its producer.
The manuscript-only source distribution builds without reading any
verification data or executing research code.

\subsection{Certificate organisation}

\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{.10\textwidth}
                >{\raggedright\arraybackslash}p{.40\textwidth}
                >{\raggedright\arraybackslash}p{.39\textwidth}}
\toprule
ID & Result or check & Principal data or calculation\\
\midrule
S1 & Local fold, uniform disks, low census and initial strip &
Directed theta evaluations, Krawczyk inequalities, rational contour segments\\
S2 & Shifted-theta rectangle &
458,753 kernel intervals, explicit transform and continuous interpolation\\
S3 & Heated AFE and analytic tail &
Scalar interval bounds, dyadic polynomial, complete norm-flow inequalities\\
S4 & Overlap rectangle and interface &
Directed finite-sum inputs, gamma jets and continuous boundary values\\
S5 & Large finite rectangle &
1,828 exact blocks, per-block error budgets and winding receipts\\
S6 & AI-assisted reviews and selected regeneration &
Separate coverage, arithmetic and theorem-assembly checks\\
\bottomrule
\end{tabular}
\end{center}

The exact dyadic coefficient object used in the tail is supplied as
\suppfile{verification/data/DH_Mobius_Boundary_Data.json}.
Its SHA-256 is
\begin{center}\small\ttfamily
eb5859d9ec02c17859abaf7e76191a1357\\
ee00fce01a314e14fdf31447bb640e.
\end{center}
The immutable computational delivery is also retained in full.
Its SHA-256 is
\begin{center}\small\ttfamily
9275111dc5fa44f52b6478878b658bbbed1\\
07e78cd23eac34f26b853b40b7c83.
\end{center}
The ordered large-run receipt digest is
\begin{center}\small\ttfamily
74bf0c0240da27514d410fe02d1bc7801\\
f9ef0ba667e28614ebf57e7713fc9ee.
\end{center}
The distribution's manifest binds all publication-specific files as
well. Checksums establish identity; the mathematical justifications for
the tests are the inequalities and proofs in this manuscript.

\subsection{Arithmetic model and execution}

The directed special-function calculations use Arb/FLINT
\cite{Johansson2017}. The long finite transforms use explicitly bounded
IEEE-754 binary64 arithmetic with round-to-nearest and gradual underflow.
Their butterfly implementation is included. The acceptance path does
not invoke a black-box floating-point FFT or assume unproved accuracy
of a platform transcendental function. The input accuracy requirements,
conversion allowances and operation counts are recorded in
Appendix~\ref{app:arithmetic}.

The full large run used Python 3.12.14, NumPy 2.3.5,
python-flint 0.9.0, SciPy 1.17.0 and mpmath 1.3.0 on x86\_64 Linux.
The dependency record contains exact executable, package, native-library
and mathematical-input identities. Fresh production runs use a separate
output directory; resume is permitted only for the identical dependency
snapshot. Ordinary assertion-enabled Python is required.

The driver first checks its exact block plan and all input identities.
Each accepted block is checked by two implementations of the geometric
predicates. The first uses a negative-real-ray count; the second uses
a positive-ray count with the endpoint-indicator correction.
The aggregate verifies contiguous coverage, receipt identities and
every connecting triangle before taking the total index.
The saved receipt set has no missing interval and no failed block.

\subsection{Verification scope}

The original finite-bridge calculation evaluated 1,279,467,950
subsegments. Its first audit checked all 1,828 receipts, all 1,827
joins, the per-block AFE allowances and 160,128 logarithm inputs.
Six selected polygons, accounting for 1,981,730 subsegments, were
regenerated. Their budgets, endpoints and signed crossings agreed with
the original records. Separate 192-bit direct sums tested selected
nodes and coefficient norms.

A further AI-assisted review using Anthropic Claude reimplemented the
finite model by direct summation. Its report records recomputation of
all 3,656 block endpoints, nine complete blocks and four windows at
large heights, together with comparisons against a separate heat-flow
evaluator. It also rederived the analytic tail formulas and reproduced
their numerical inputs. These supplementary floating-point checks did
not rerun the directed-arithmetic producers or review the AFE proof.
The dated notes and their stated limitations are retained in
\suppfile{verification/final_review/claude_notes/}.

The dated verification records accompanying this revision include a
separate enclosure of the local fold. A shifted Fourier integral gives
the first four spatial derivatives at the midpoint of the box in
Theorem~\ref{thm:main}. With a new dyadic preconditioner, the interval
test bounds the two coordinate displacements by
$4.365\times10^{-31}$ and $3.503\times10^{-32}$, both below the box
radius $5\times10^{-31}$. The full shifted-theta rectangle was also
regenerated from its 458,753 kernel nodes. All 12,952,144 segments
passed the clearance test and the winding was zero.

A separate execution rebuilt all 1,828 polygons of the large finite
contour from the archived model inputs. It used the original numerical
evaluator and a second implementation of the geometric tests. The
latter checked each of the 1,279,467,950 subsegments against its error
allowance and recomputed its signed ray crossings. The 1,827
connecting segments passed their tests. The increments over the
blocks and over the joins each summed to zero. Section~\ref{dhtail:mainsection}
supplies the analytic exclusion beyond this finite range.

\subsection{Authorship and use of artificial intelligence}

OpenAI ChatGPT, including Codex, assisted with mathematical development,
code generation, checking and manuscript preparation. Anthropic Claude
contributed separately coded numerical checks and reviews of the global
argument and analytic tail. The author is responsible for the
mathematical statements, proofs, code and conclusions. These AI-assisted
research checks are not external peer review.
\section*{Acknowledgement}
I thank Pedro J. C\'aceres for checking the passage from the polynomial
heat flows to the entire flow in Theorem~\ref{dhcontract:marked}
and for suggesting clarifications to its proof.
\appendix
\section{Directed arithmetic and transform error bounds}\label{app:arithmetic}

This appendix specifies the numerical model used for the finite
certificates. Analytic approximation errors and floating-point evaluation
errors are kept separate until the final continuous tube is formed.
Arb balls are used for special functions and scalar majorants
\cite{Johansson2017}; the elementary forward-error notation follows
\cite{Higham2002}. The infinite trapezoidal error estimates use the
strip-boundary formula discussed in \cite{TrefethenWeideman2014}.

\subsection{Elementary arithmetic, conversions and positive sums}

Let $u=2^{-53}$ and $\gamma_m=mu/(1-mu)$. Each normal binary64 elementary
operation is correctly rounded to nearest. Underflow is gradual, with
an additive allowance for subnormal results. Unsafe reassociation is
excluded by using explicit separate array operations. The runtime checks
mantissa size, rounding mode and subnormal support.

Arb endpoints converted to binary64 are re-entered exactly and checked
on the required side. Positive additions, multiplications and divisions
used to build envelopes are followed by an outward adjacent-float step.
If $K$ nonnegative inputs are reduced, a sufficient upper bound is
\[
\frac{\operatorname{flsum}+K2^{-1022}}{1-Ku}.
\]
Along any summation path there are at most $K$ additions and
$(1-u)^K\ge1-Ku$; this proves the inequality for sequential or
pairwise positive summation. Signed coefficients are first enclosed in
magnitude and then given their exact mod-five signs.

The logarithm table contains 160,128 binary64 points. For each entry
$v_n$, directed re-entry proves
\[
|v_n-\log n|<2^{-48}.
\]
The table and the receipt binding that inequality are checked by
cryptographic identity before use. The largest directed error upper
bound in an independent re-enclosure is less than $8.882\times10^{-16}$.
Uncertainty in these inputs is propagated by the caller of every
elementary routine.

\subsection{Certified elementary functions}

The fast routines use polynomial evaluation, exact binary scaling,
integer selection and rounded elementary arithmetic. Their coefficient
tables are constructed in Arb and stored as exact hexadecimal binary64
literals. The bounds below apply at exact binary64 input points.

\paragraph{Unit phase.}
For $|x|\le2^{32}$, choose
$k=\operatorname{rint}(x(2/\pi)_{\rm fl})$ and form the rounded
remainder $r=x-k(\pi/2)_{\rm fl}$.
The chosen integer gives $|r|<0.786$, including ties, and the reduction
error relative to $x-k\pi/2$ is at most $4u(|x|+2)$.
Sine and cosine are evaluated to degrees 21 and 20 by Horner's rule.
The Taylor remainders are bounded by $0.786^{23}/23!$ and
$0.786^{22}/22!$, while coefficient conversion and arithmetic cost at
most $\gamma_{64}\cosh(0.786)$. Their sum is below $2^{-43}$.
Quadrant reconstruction uses exact sign changes and component swaps.
A sufficient complex modulus error, including evaluation of the budget,
is
\begin{equation}\label{arith:phase}
E_p(X)=2\{4u(X+2)+2^{-43}\}+2^{-42},\qquad X\ge|x|.
\end{equation}
Additional real argument uncertainty $\eta$ adds at most $\eta$,
because $e^{\ii x}$ is 1-Lipschitz on the real line.

\paragraph{Real exponential.}
For $-700\le x\le32$, reduction by $\log2$ leaves a remainder of
absolute value below $0.347$, with reduction error below $4u\,702$.
The degree-16 exponential polynomial has remainder
$e^{0.347}0.347^{17}/17!$ and arithmetic allowance
$\gamma_{40}e^{0.347}$.
Combining those bounds gives relative error below $E_e=2^{-38}$.
Binary scaling is exact because the output remains normal on this
domain. Multiplication by the unit-phase routine gives relative complex
error at most
\[
2\{E_e+(1+E_e)E_p+2u(1+E_e)(1+E_p)\}.
\]
An additional log-input displacement $\delta$ contributes the factor
$e^{|\delta|}-1$ before this evaluation allowance is applied.

\paragraph{Small logarithm.}
For $|x|\le0.05$, the degree-14 series for $\log(1+x)$ is bounded on
the enlarged interval $|x|\le0.051$. Its tail is at most
$0.051^{15}/(15(1-0.051))$ and its arithmetic error is at most
$\gamma_{40}[-\log(1-0.051)]$. Their sum is below $2^{-48}$.
Additional input uncertainty is multiplied by at most $1/(1-0.051)$.

\paragraph{Gaussian smoothing.}
For $F_\lambda(x)=\frac12\erfc(-x/(2\sqrt\lambda))$ with
$\lambda=1/10$, use degree-20 Taylor polynomials centred at
$c=j/4$, $-16\le j\le16$. The local displacement has absolute value
at most $1/8$, and its subtraction is exact by Sterbenz's lemma or by
subtraction of zero.
If $F'_\lambda(c+h)=\sum g_jh^j$, then
\[
g_0=\frac{e^{-c^2/(4\lambda)}}{2\sqrt{\pi\lambda}},\qquad
g_j=\frac{-c g_{j-1}/(2\lambda)-g_{j-2}/(2\lambda)}j,
\]
with the absent $g_{-1}$ term zero.
Integration and differentiation produce the tables for $F_\lambda$,
$F'_\lambda$ and $F''_\lambda$.
On the complex unit circle about each centre, their moduli are bounded
by 12, 11 and 275. Cauchy's estimate bounds each remainder by
$M(1/8)^{21}/(1-1/8)$.
Every row has weighted coefficient norm below two and conversion error
below $2^{-52}$; the Horner allowance is
$\gamma_{42}(2+2^{-52})$.
The resulting errors are below $2^{-43}$ for $F_\lambda$ and below
$2^{-40}$ for its first two derivatives.

Outside $[-4,4]$, the values 0 and 1, or zero for the derivatives,
have errors below $1.873\times10^{-19}$,
$3.790\times10^{-18}$ and $7.580\times10^{-17}$ respectively.
Clipping the computed CDF to $[0,1]$ cannot increase its error.
Global Lipschitz constants 1, 2 and 5 respectively propagate additional
real input uncertainty. These follow by maximising the Gaussian density
and its first two derivatives.

\subsection{Explicit radix-two transforms}

The transform is a fixed butterfly algorithm. Primitive roots of unity
are enclosed directly, and all other roots are products of the seed
factors. For the admitted transform lengths, their total absolute error
is below $2^{-44}$. A butterfly contributes less than $2^{-43}$ times
the input absolute norm. The recurrence for a transform of length $2^m$
therefore gives a forward allowance
\[
(m+1)2^{-43}\sum_j|a_j|.
\]
The low-height theta transform uses $m=25$, the overlap transform
$m=16$, and the large-bridge transforms have $m\le19$.
Permutation, exact sign changes and component swaps add no arithmetic
error. Blocking disjoint butterflies changes no dependency path.
The scalar checks include the higher-order product factors and verify
that they fit inside the displayed allowances.

For the theta rectangle the real exponential weights are generated
from at most nineteen primitive factors.  Each primitive has relative
error below \(2u\), and the whole grid has relative error bounded by
\[
\{(1+2u)(1+u)\}^{19}-1<2^{-44}.
\]
Coefficient formation receives the separate allowance \(2^{-49}\).
With \(J=458753\), the positive mass sums are inflated by \(10^{-8}\),
which exceeds \(4Ju/(1-4Ju)\).
For the vertical theta sums, the exponential and phase errors,
two complex products, and the pairwise reduction are bounded by
\[
(1+2^{-44})^2(1+4u)^2(1+u)^{22}-1<2^{-40}.
\]
The directed kernel radii and the quadrature error
are added separately.

For the large bridge, the centre phase is formed from
$\omega=T_c+t_0\pi/8$. If $\omega_0$ is its stored approximation and
$x_{\max}$ bounds the phase argument, the input phase error is bounded by
\begin{equation}\label{arith:phaseinput}
12|\omega-\omega_0|+|\omega|2^{-48}
 +2^{-52}(x_{\max}+1).
\end{equation}
This includes both operand errors and multiplication rounding.
The exact-input phase error \eqref{arith:phase} is then added.
Multiplying a real amplitude by the resulting complex phase receives
a further relative allowance $2^{-49}$.

The stored centred frequency is obtained by subtracting 6 from the
cached logarithm, multiplying by $S=M/32$, choosing an integer bin $k$
and retaining the residual $r$. The subtraction from the nearest
integer is exact by Sterbenz's lemma when $k\ne0$, and trivially exact
when $k=0$. Scaling by $S$ is exact. The true frequency displacement is
therefore less than $2^{-48}+2^{-50}<2^{-47}$.
Over $|T-T_c|\le H$ it changes the phase by at most $H2^{-47}$.
The residual Taylor argument is bounded by $\pi/2$.

Each degree-12 moment has at most 24 scalar products or divisions on
a path, covered by a relative allowance $2^{-42}$.
Grouping at most $K$ terms in a bin costs at most $2\gamma_K$ in
complex norm. The transform contributes at most $20\,2^{-43}$,
and final Horner evaluation contributes at most $2^{-42}$ times its
positive majorant. Both the residual moment majorant and its derivative
are below six times the phased mass. Rounding its scaled argument
costs below $2^{-48}$. Thus a sufficient lumped arithmetic allowance
per unit phased mass is
\begin{align}
6\bigl[&(1+2\gamma_K)(1+2^{-42})(1+20\,2^{-43})
        (1+2^{-42})-1\bigr]+6\,2^{-48}\notag\\
&<2.297255720\times10^{-10}<2^{-27},\qquad K\le160128.
\label{arith:lumped}
\end{align}
The producer assigns $2^{-27}$ and checks this inequality per block.
The analytic residual-series remainder is added separately.

For additive underflow, assigning $2^{-1022}$ per operation and
bounding the moment, grouping, butterfly and Horner path amplification
gives fewer than $2^{70}$ such units. The separate allowance $2^{-690}$
is larger. Subsequent reconstruction paths have fewer than 100
operations and bounded amplification, with additional absolute slack.
No overflow occurs in the admitted domains.

\subsection{Virtual nodes and the gamma ratio}

For the 64-node interpolation, each exact rational weight vector at
offset $1/4$, $1/2$ or $3/4$ has absolute sum below three.
Conversion, multiplication and summation contribute less than
$2^{-45}$ times the absolute weighted sum, using the componentwise
dot-product bound. The numerical coarse error is therefore amplified
by at most three, and the analytic bandwidth-six remainder is
\eqref{eq:firremainder}.

The gamma ratio has a directed degree-five log jet at $T_c$.
The normalised quarter-grid coordinate $(T-T_c)/H$ is exactly dyadic.
The polynomial error consists of the sum of coefficient-conversion
errors, $2^{-46}$ times the coefficient absolute sum, and absolute
slack $2^{-900}$. Add the analytic remainder
\[
B_R=\frac{4H}{6}(H/T_{\min})^5
 +2t_0(L_{\max}+6)(H/T_{\min})^6.
\]
If the total log error is $\delta$, exponentiation contributes relative
error at most $e^\delta-1$. The exact-point exponential allowance,
centre-value conversion and final product error are then combined
multiplicatively. The result bounds $|\widehat R-R|$ by
$\rho E_R$, with $\rho$ a bound on the exact ratio.

Carrier factors are entries in a table of $32d$ directed roots of unity
for subdivision $d$. Each binary64 conversion has error below $2^{-51}$,
and its table index is computed by exact integer arithmetic.
If $p,m$ bound the interpolated plus and minus errors, the unrounded
reconstruction error is at most
\[
p+\rho m+\rho(M_-+m)E_R.
\]
Carrier conversions and the final products and sum add less than
$2^{-46}$ times the total absolute term bound, including those errors.
This is the node error relative to the exact frozen finite model.
The uniform AFE, tail and freezing errors are added afterward as in
\eqref{eq:largetube}.

\subsection{Exact geometry and independent checks}

For binary64 complex endpoints $p,q$, both coordinates are exact dyadic
rationals. The squared distance of the chord to zero is its smaller
endpoint squared norm if the perpendicular foot is outside the segment;
otherwise it is
\[
\frac{\det(p,q)^2}{|q-p|^2}.
\]
Comparing that rational number with the squared tube radius is an exact
fallback for inconclusive directed tests. Nonfinite quantities and
nonpositive margins are rejected before winding is evaluated.

The negative-ray counter uses the half-open classification $\im z>0$.
An upward crossing with negative real intercept contributes $-1$;
a downward crossing contributes $+1$. Axis vertices are treated by
the same half-open convention. Determinants are resolved exactly when
their directed sign enclosure includes zero.
The second counter computes the positive-ray count and subtracts the
change in the endpoint upper-half-plane indicator. The identity follows
because the signed sum of all real-axis crossings telescopes to that
indicator change. The two formulae therefore agree for open paths as
well as closed ones.

The independent receipt audit rechecks the exact tube-radius rounding,
every connector triangle, source identities and contiguous coverage.
The numerical tests at selected nodes and regenerated polygons provide
additional implementation checks. They are supplementary to the
uniform mathematical bounds, which control every point of each
accepted segment.


\begin{thebibliography}{19}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Balanzario and S{\'a}nchez-Ortiz(2007)]{BalanzarioSanchezOrtiz2007}
Eugenio~P. Balanzario and Jorge S{\'a}nchez-Ortiz.
\newblock Zeros of the {Davenport--Heilbronn} counterexample.
\newblock \emph{Mathematics of Computation}, 76\penalty0 (260):\penalty0
  2045--2049, 2007.
\newblock \doi{10.1090/S0025-5718-07-01999-0}.
\newblock URL \url{https://doi.org/10.1090/S0025-5718-07-01999-0}.

\bibitem[Bombieri and Ghosh(2011)]{BombieriGhosh2011}
Enrico Bombieri and Amit Ghosh.
\newblock Around the {Davenport--Heilbronn} function.
\newblock \emph{Russian Mathematical Surveys}, 66\penalty0 (2):\penalty0
  221--270, 2011.
\newblock \doi{10.1070/RM2011v066n02ABEH004740}.
\newblock URL \url{https://www.mathnet.ru/eng/rm9410}.

\bibitem[C{\'a}ceres(2026{\natexlab{a}})]{Caceres2026DHBounds}
Pedro C{\'a}ceres.
\newblock Cross-energy of {Dirichlet} partial sums. {Part} 35: {How} long can
  an off-line zero survive the {de Bruijn--Newman} heat flow? {An} explicit
  lower bound for {$\Lambda$} forced by a zero off the critical line.
\newblock Hexagon 2610.00207v2, 2026{\natexlab{a}}.
\newblock URL \url{https://hexagonmath.org/2610.00207v2}.
\newblock Preprint, version 2; see Theorem 10.2 for the Davenport--Heilbronn
  bound.

\bibitem[C{\'a}ceres(2026{\natexlab{b}})]{Caceres2026PrimeZeta}
Pedro C{\'a}ceres.
\newblock Cross-energy of {Dirichlet} partial sums. {Part} 9: {Zeros} of the
  prime zeta function in its half-plane of absolute convergence.
\newblock Hexagon 2610.00452v2, 2026{\natexlab{b}}.
\newblock URL \url{https://hexagonmath.org/2610.00452v2}.

\bibitem[{D. H. J. Polymath}(2019)]{Polymath2019}
{D. H. J. Polymath}.
\newblock Effective approximation of heat flow evolution of the {Riemann}
  {$\xi$} function, and a new upper bound for the {de Bruijn--Newman} constant.
\newblock \emph{Research in the Mathematical Sciences}, 6:\penalty0 31, 2019.
\newblock \doi{10.1007/s40687-019-0193-1}.
\newblock URL \url{https://arxiv.org/abs/1904.12438}.

\bibitem[Davenport and Heilbronn(1936)]{DavenportHeilbronn1936}
H.~Davenport and H.~Heilbronn.
\newblock On the zeros of certain {Dirichlet} series.
\newblock \emph{Journal of the London Mathematical Society}, s1-11\penalty0
  (3):\penalty0 181--185, 1936.
\newblock \doi{10.1112/jlms/s1-11.3.181}.
\newblock URL \url{https://doi.org/10.1112/jlms/s1-11.3.181}.

\bibitem[de~Bruijn(1950)]{deBruijn1950}
N.~G. de~Bruijn.
\newblock The roots of trigonometric integrals.
\newblock \emph{Duke Mathematical Journal}, 17\penalty0 (3):\penalty0 197--226,
  1950.
\newblock \doi{10.1215/S0012-7094-50-01720-0}.
\newblock URL \url{https://doi.org/10.1215/S0012-7094-50-01720-0}.

\bibitem[Dobner(2021)]{Dobner2021}
Alexander Dobner.
\newblock A proof of {Newman}'s conjecture for the extended {Selberg} class.
\newblock \emph{Acta Arithmetica}, 201\penalty0 (1):\penalty0 29--62, 2021.
\newblock \doi{10.4064/aa200603-23-7}.
\newblock URL \url{https://arxiv.org/abs/2005.05142}.

\bibitem[Higham(2002)]{Higham2002}
Nicholas~J. Higham.
\newblock \emph{Accuracy and Stability of Numerical Algorithms}.
\newblock Society for Industrial and Applied Mathematics, Philadelphia, second
  edition, 2002.
\newblock \doi{10.1137/1.9780898718027}.
\newblock URL \url{https://epubs.siam.org/doi/book/10.1137/1.9780898718027}.

\bibitem[Johansson(2017)]{Johansson2017}
Fredrik Johansson.
\newblock {Arb}: Efficient arbitrary-precision midpoint-radius interval
  arithmetic.
\newblock \emph{IEEE Transactions on Computers}, 66\penalty0 (8):\penalty0
  1281--1292, 2017.
\newblock \doi{10.1109/TC.2017.2690633}.
\newblock URL \url{https://arxiv.org/abs/1611.02831}.

\bibitem[McGreevy(2026)]{McGreevy2026DHBounds}
J.~W. McGreevy.
\newblock Arithmetic unitarity {IVa}: Counting ghosts---spinor vacua, saddles,
  the {Weil} positivity ladder, and the prime side.
\newblock ai.viXra:2610.0056v1, 2026.
\newblock URL \url{https://ai.vixra.org/abs/2610.0056}.
\newblock Preprint; Chapter 56, Theorem 7.6 reports a Davenport--Heilbronn
  lower bound.

\bibitem[Newman(1976)]{Newman1976}
Charles~M. Newman.
\newblock {Fourier} transforms with only real zeros.
\newblock \emph{Proceedings of the American Mathematical Society}, 61\penalty0
  (2):\penalty0 245--251, 1976.
\newblock \doi{10.1090/S0002-9939-1976-0434982-5}.
\newblock URL \url{https://www.jstor.org/stable/2041319}.

\bibitem[Newman and Wu(2020)]{NewmanWu2020}
Charles~M. Newman and Wei Wu.
\newblock Constants of {de Bruijn--Newman} type in analytic number theory and
  statistical physics.
\newblock \emph{Bulletin of the American Mathematical Society}, 57\penalty0
  (4):\penalty0 595--614, 2020.
\newblock \doi{10.1090/bull/1668}.
\newblock URL \url{https://arxiv.org/abs/1901.06596}.

\bibitem[{Nozero Day}(2026)]{NozeroDay2026DHBounds}
{Nozero Day}.
\newblock Bounds for the {de Bruijn--Newman} constant of the
  {Davenport--Heilbronn} function.
\newblock Online research manuscript, October 2026.
\newblock URL
  \url{https://github.com/n0zer0d4y/debruijn-newman-large-sieve/blob/8a171becf632e9d40c6db2cd0d97812c9bfdde6c/papers/03-davenport-heilbronn-lambda/main.md}.
\newblock Dated 4 October 2026; unrefereed draft. The upper bound retains open
  analytic items O1--O4. Inspected at commit 8a171bec.

\bibitem[Raymond(2026)]{RaymondQ15}
Dale~James Raymond.
\newblock An exact positive {de Bruijn--Newman} constant for an {Epstein} zeta
  function, December 2026.
\newblock URL \url{https://doi.org/10.5281/zenodo.24741562}.
\newblock Preprint and reproducibility archive, version 1.0.0, 2 December 2026;
  also available as Hexagon 2612.00205v1.

\bibitem[Spira(1994)]{Spira1994}
Robert Spira.
\newblock Some zeros of the {Titchmarsh} counterexample.
\newblock \emph{Mathematics of Computation}, 63\penalty0 (208):\penalty0
  747--748, 1994.
\newblock \doi{10.1090/S0025-5718-1994-1254148-8}.
\newblock URL \url{https://doi.org/10.1090/S0025-5718-1994-1254148-8}.

\bibitem[Stopple(2014)]{Stopple2014}
Jeffrey Stopple.
\newblock Notes on low discriminants and the generalized {Newman} conjecture.
\newblock \emph{Functiones et Approximatio Commentarii Mathematici},
  51\penalty0 (1):\penalty0 23--41, 2014.
\newblock \doi{10.7169/facm/2014.51.1.2}.
\newblock URL \url{https://arxiv.org/abs/1301.3158}.

\bibitem[{teal-sea}(2026)]{TealSea2026DHBounds}
{teal-sea}.
\newblock Results: two-sided bounds for the {de Bruijn--Newman} constant of the
  {Davenport--Heilbronn} function.
\newblock zeta-lab online research record, 2026.
\newblock URL
  \url{https://zeta.teal-sea.com/read/hunts/lambda_dh_bounds/RESULTS.html}.
\newblock Online research record, stated revision 18 August 2026;
  heat-normalization conversion is discussed explicitly.

\bibitem[Trefethen and Weideman(2014)]{TrefethenWeideman2014}
Lloyd~N. Trefethen and J.~A.~C. Weideman.
\newblock The exponentially convergent trapezoidal rule.
\newblock \emph{SIAM Review}, 56\penalty0 (3):\penalty0 385--458, 2014.
\newblock \doi{10.1137/130932132}.
\newblock URL \url{https://epubs.siam.org/doi/10.1137/130932132}.

\end{thebibliography}
\end{document}